\documentclass[12pt,oneside]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,textwidth=5.48in,textheight=7.95in,centering,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[unicode,colorlinks=true,allcolors=black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Polar scaling with causal lists and dynamic frozen bits},pdfauthor={David Ganz}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F_2}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Ar}{Ar{\i}kan}

\newcommand{\cI}{\mathcal I}
\newcommand{\cF}{\mathcal F}

\newcommand{\cD}{\mathcal D}
\newcommand{\cJ}{\mathcal J}

\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{^{\mathsf T}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Bin}{Bin}

\DeclareMathOperator{\Pois}{Pois}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\title{Polar scaling with causal lists\\and dynamic frozen bits}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We compare the rate gaps of successive cancellation and successive
cancellation list decoding for the binary polar transform. On every
fixed nontrivial binary memoryless symmetric channel, their lower and
upper logarithmic decay rates agree separately whenever the logarithm
of the list size is subpolynomial in the blocklength. This includes
polynomial lists at every fixed block error target strictly between
zero and one. The decoder uses prefix likelihoods with future bits
averaged uniformly and symmetric tie breaking.

For larger lists we bound the gap by a polarization moment at an
earlier depth. Allowing linear dynamic frozen bits, we match this
converse up to powers of the logarithm throughout the range from one
path to a logarithmic list size of order the square root of the
blocklength, with a sufficiently small constant. The construction
rounds cumulative capacities and reserves the last information
positions in each block for random parity checks.

We also prove a converse for trees with varying binary kernels.
Combined with the fixed-kernel upper bound of Peng and Wu, it gives
the first Gaussian correction to the optimal scaling exponent as the
arity bound grows.
\end{abstract}

\newpage
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

A decoder that can keep several prefixes alive need not pay for a
wrong local decision immediately. How long can it postpone payment?
At one cut, a list of size $L$ can absorb about $\log L$ bits of
uncertainty. There are many cuts. Charging $\log L$ at every one
loses even the first-order rate, while using only the final cut
forgets the decoding order. The choice of cuts is the central issue
in this paper.

We use logarithms to base two for information and write $\ln$ for
natural logarithms. The channel $W$ has binary input, independent
uses, and an output symmetry exchanging the two input laws. We fix
its uniform-input information $I=I(W)$ with $0<I<1$. A code of length
$N$ and rate $R$ has signed gap $I-R$. Unless otherwise stated the
block error target $e$ is fixed in $(0,1)$. Constants can depend on
the channel and the target.

\subsection{Three questions}

The binary transform of \Ar{} \cite{Arikan} produces an ordered set of
bits. Successive cancellation (SC) makes an irrevocable decision at
each information position. Successive cancellation list decoding
(SCL) of Tal and Vardy \cite{TV} keeps up to $L$ paths. We ask for
the best rate over the information set. This optimization matters
even when $L$ is fixed, since the best set for SC need not be the
best set for a particular list.

Mondelli, Hassani and Urbanke \cite{List} studied list size and
scaling for maximum a posteriori (MAP) list decoding and a genie
version of SC. They explicitly distinguished the SCL question.
A final MAP list can use all the frozen values when deciding which
prefixes deserve to survive. A causal path metric can only impose
the frozen conditions already reached. Even a genie correcting a
few decisions makes a different use of its resources.

We address three questions about this distinction.
\begin{enumerate}
\item Can a fixed or polynomial list change the exponent of the
optimal gap for the original polar transform?
\item At what scale does a larger list become useful if the frozen
conditions can include causal linear checks?
\item Can a tree that varies its ordered kernel from node to node
remove the first correction to the large-kernel scaling exponent?
\end{enumerate}

For the first question we prove equality of two pairs of logarithmic
rates. There is no need to assume that the gap has a limiting power.
For the second we identify an earlier polarization depth that
controls the optimal gap up to polylogarithmic factors. For the
third we prove the converse by a test function valid simultaneously
at all orders up to the allowed maximum.

\subsection{A moment at a shorter length}

Take $N=2^n$. Follow one uniformly random branch of the binary
polarization tree for $m$ steps and write $I_m$ for its capacity.
The sequence we use is
\begin{equation}\label{moment}
 M_m=\E[I_m(1-I_m)],\qquad M_0=I(1-I).
\end{equation}
For a width $L\ge1$ put
\begin{equation}\label{scale}
 b=1+\log L,\qquad
 m(b)=\max\{0,\lfloor n-2\log b\rfloor\}.
\end{equation}
The rounding in this definition costs an absolute factor. The
quantity $2^{n-m(b)}$ is comparable to $b^2$ in the range of
interest. It is the block size at which fluctuations of posterior
information can compete with the available list budget.

Let $G_n^{\rm st}(L,e)$ denote the capacity minus the largest
feasible rate using ordinary frozen bits. Write $G_n^{\rm dyn}(L,e)$
for the corresponding quantity with linear dynamic frozen bits.
Both use the specified SCL rule with width $L$. Section~\ref{model}
gives the full conventions. In particular no search over future
constraints enters the path score.

\begin{theorem}[Causal list bounds]\label{main}
There are positive constants $c,C,\kappa$, depending at most on
$W,e$, such that for all sufficiently large $n$ and all positive
integer widths with $b\le\kappa\sqrt N$,
\begin{align}
 c\,\frac{M_{m(b)}}{b}
 &\le G_n^{\rm dyn}(L,e)\le G_n^{\rm st}(L,e)
 \le C(1+n)^2 M_n, \label{static}\\
 G_n^{\rm dyn}(L,e)
 &\le C(1+n)^5\frac{M_{m(b)}}{b}.\label{dynamic}
\end{align}
The lower bound applies even to survival of the true word at every
cut, without a final decision. The upper bounds include the final
decision.
\end{theorem}

The power five leaves slack in the estimates. It is useful to
keep the same function of $b$ on both sides of the dynamic comparison.
The result for static codes at large widths is one-sided relative
to this finer scale.

\begin{corollary}[Small lists]\label{small}
Suppose $1+\log L_N=N^{o(1)}$. For either gap in
Theorem~\ref{main},
\[
 \frac{-\log G_n(L_N,e)}{n}
   -\frac{-\log M_n}{n}\longrightarrow0 .
\]
In particular the lower limits agree, the upper limits agree, and
each agreement holds across different fixed error targets.
\end{corollary}
\begin{proof}
We will show $M_m\ge M_n>0$ for $m\le n$. Thus the gaps lie
between $cM_n/b$ and $C(1+n)^2M_n$. Taking logarithms proves the
claim.
\end{proof}

This includes ordinary SC, polynomial lists, and widths as large as
$2^{(\log N)^a}$ for every fixed $a>0$. If the exponent is defined
as the infimum of $u>0$ allowing an eventual bound $O(N^{-1/u})$,
it is the reciprocal of the lower logarithmic rate, with the usual
infinite convention. Indeed every power strictly below the lower
limit is eventually attained and every larger one fails infinitely
often. No assertion about attainment at the endpoint is needed.

\begin{corollary}[Growing budgets]\label{interpolate}
Suppose $M_n=2^{-\beta n+o(n)}$ and $b=N^{\theta+o(1)}$ with
$0\le\theta<1/2$. Then
\[
 G_n^{\rm dyn}(L_N,e)
 = N^{-\beta-(1-2\beta)\theta+o(1)}.
\]
The same expression is a lower bound, in logarithmic scale, for
static frozen bits. At $b\asymp\sqrt N$ with $b\le\kappa\sqrt N$,
the dynamic gap is $N^{-1/2+o(1)}$ even without the hypothesis
on $M_n$.
\end{corollary}
\begin{proof}
In the first case $m(b)=(1-2\theta)n+o(n)$. In the second case
$m(b)$ is bounded. Apply both bounds with this same integer.
\end{proof}

\subsection{How dependence enters}

At a depth with $r$ nodes we see $B=N/r$ copies of a length-$r$
experiment. Each node occupies a consecutive interval of $B$ final
positions. If the node entropy is bounded away from zero and one,
its total posterior surprisal typically exceeds its mean by order
$\sqrt B$ on one side of its distribution. Surprisals at different
nodes can be strongly dependent. Moreover the set of blocks on
which the decoder is allowed to fail can have probability very close
to one. A lower bound in mean alone cannot rule out concentrating
all the fluctuation on the failure event.

We prove that a positive fraction of the total possible upward
fluctuation occurs with probability arbitrarily close to one, as
soon as the number of interior nodes greatly exceeds $\sqrt r$ and
$B$ is large. Two features allow the dimension to grow freely.
Observation hiding controls every bounded linear combination, and
a smooth function of an average pays only an average third moment
in a replacement argument.

At a successful cut the frozen symbols must supply the uncertainty
left over after the list allowance. We sum this inequality over
the interior nodes. To keep the total signed gap, we must also
account for the other nodes. We merge their positions into
intervals, after a deterministic choice of which interior nodes
have a nonnegative budget relative to their mean. This step uses
only a number of charges proportional to the number of interior
nodes, even when their density goes to zero.

In the reverse direction random triangular constraints must remove
enough competitors at the end while protecting the true path at
every earlier cut. The relevant tests are on all intervals starting
at a possible first divergence. We treat very low capacity blocks
together by a single likelihood estimate. A separate charge of even
one bit per such block could exceed the entire claimed rate gap.

\subsection{Relation to previous work}

The distinction between the rate of polarization and the rate gap
at fixed block error appears throughout the scaling literature.
The basic transform and its reliability estimates originate in
\cite{Arikan,AT}. Exponents of general kernels for polarization
speed were studied in \cite{KSU}. For finite-length scaling and its
relation to approximation by powers see \cite{HAU,GX,MHU,WLVG}.
The probability of the first error given a correct past is a natural
quantity in that literature. Summing those probabilities gives an
upper estimate on block error. Reversing this argument on a list
would require control of many paths.

The list algorithm and likelihood implementations are developed in
\cite{TV,LLR}. The distinction between loss of the correct path and
a wrong decision among survivors is also used by Piao et al.\
\cite{Piao}. Co\c{s}kun and Pfister \cite{CP} study information
quantities governing the list size needed for maximum-likelihood
behavior. We optimize the information positions at a prescribed
block error and compare powers of the capacity gap. Our converse
does not require the list procedure to reproduce an optimal
decoder.

Dynamic frozen symbols and their use in polar subcodes go back
to Trifonov and Miloslavskaya \cite{TM,Sub}. A linear equation whose
last nonzero coefficient occurs at position $i$ can be imposed
when that position is reached. The construction here chooses the
locations by rounding sums of synthesized capacities. The random
coefficients can involve all earlier bits. The proof is an
existence argument, with no guarantee of rapid code construction.
It uses collision probabilities in the spirit of universal hashing
\cite{CW}.

The variance calculation is related to varentropy under
polarization \cite{ArikanV}. We use the observation-hiding argument
attributed to Eriksson \cite{Eriksson} by Peng and Wu
\cite[observation-hiding argument]{PW}. We give the proof, including its extension
to signed weights. The stationary moment comparison used for the
binary transform follows the approach discussed in
\cite[discussion of stationary branch entropy]{PW}. We include its
endpoint estimates in full. The transfer from a family of
one-coordinate experiments to simultaneous upward fluctuations uses
the Gaussian Poincar\'e inequality \cite{Ledoux} and a smooth
replacement argument of the kind developed in \cite{Chatt}.

Large-kernel results on the erasure channel and large alphabets
include \cite{FHMV,PU}. Kernel selection and near-optimal
polarization are considered in \cite{GRY,WD,WG}. Peng and Wu
\cite[Large fixed kernels]{PW} identify a Gaussian correction for
a matrix used repeatedly under SC. We prove a lower bound that
allows a deterministic choice of matrix and arity at each node
as well as growing lists. We use their fixed-matrix achievability
bound only for the matching direction of the tree result.
In particular, no numerical certificate for the value of a
binary scaling exponent enters Theorem~\ref{main}.

\section{Posterior probabilities and list conventions}\label{model}

\subsection{The all-fair experiment}

Let $W_0,W_1$ be probability laws on a measurable output space.
A measurable involution $\tau$ exchanges them. Write
$Q=(W_0+W_1)/2$. For a fair input $X$, the posterior mass at
$x$ given $Y=y$ has a version
\[
 p_x(y)=\tfrac12\,dW_x/dQ(y).
\]
We choose versions with $p_x(\tau y)=p_{x+1}(y)$ outside a common
null set. This follows by averaging versions over the two-element
group. All additions on binary vectors are over $\F$.
All entropy calculations use a finite input and densities relative
to its output mixture, so a countable output alphabet is unnecessary.
By symmetry and concavity the fair input achieves capacity.

Draw $N$ independent pairs $(X_j,Y_j)$ according to this law.
An invertible binary matrix $A$ gives the ordered vector $U=AX$.
Thus $U$ is uniform. The channel encoder, given $U$, uses
$X=A^{-1}U$. For $u\in\F^N$ write
\begin{equation}\label{prob}
 P_N(u\mid Y)=\prod_{j=1}^N p_{(A^{-1}u)_j}(Y_j).
\end{equation}
Summing over unconstrained continuations defines $P_i(u_{\le i}\mid
Y)$, with $P_0=1$. Use lower-case $\pi_i$ for the transition from
$P_{i-1}$ to $P_i$. On a zero-mass parent assign any probability
vector, for example the fair one. Such a parent is never the true
one outside a null set.

The realized posterior information content, or surprisal, is
\[
 S_i=-\log\pi_i(U_i\mid U_{<i},Y),\qquad
 S_D=\sum_{i\in D} S_i.
\]
For an interval $D=[l,t]$ of integer positions we have
\begin{equation}\label{chain}
 2^{-S_D}=P_t(U_{\le t}\mid Y)/P_{l-1}(U_{<l}\mid Y).
\end{equation}
The means $h_i=\E S_i$ are the entropies of the synthesized
channels, whose outputs are $(U_{<i},Y)$. Put $c_i=1-h_i$. The
chain rule and invertibility give
\begin{equation}\label{conservation}
 \sum_{i=1}^N h_i=N(1-I),\qquad \sum_{i=1}^N c_i=NI .
\end{equation}

\subsection{Triangular constraints}

Set a deterministic information set $\cI$ and write
$\cF=[N]\setminus\cI$. At position $i\in\cF$ impose
\begin{equation}\label{checks}
 U_i=d_i+\sum_{j<i}a_{ij}U_j .
\end{equation}
Static freezing means $a_{ij}=0$ for every $i,j$. Dynamic freezing
allows an arbitrary fixed binary row at each check. Information
bits are independent and fair. The code has dimension $|\cI|$ for
the zero syndrome, and the other syndromes give translates of it.
Indeed the map sending $u$ to its information coordinates and the
left sides $u_i+\sum_{j<i}a_{ij}u_j$ in their original positions is
unit lower triangular. In the all-fair experiment the full syndrome
is uniform and independent of the information coordinates.

At an information position the list extends each path by both bits.
If more than $L$ extensions are present, it keeps the $L$ highest
scores $P_i$. At a check it uses \eqref{checks} on each path.
A final highest-scoring survivor is output. Ties are resolved by
independent uniform random orders at each cut and at the final
choice, or by a rule with the same translation symmetry. Width one
gives SC with the stated conventions.

For any fixed syndrome through time $i$, every admissible prefix
has posterior proportional to $P_i$ conditional on $Y$ and those
syndrome coordinates. Only the common normalizer changes. This
is because the imposed event depends just on the prefix. Imposing
a future syndrome coordinate could change the relative scores. We
exclude that operation throughout.

\begin{lemma}[Symmetry]\label{symmetry}
For fixed triangular rows, the success probability of the list
rule is the same for every syndrome. The same statement holds for
survival alone. Moreover the law of the vector of realized
surprisals is invariant under fixing the transmitted vector at any
particular value.
\end{lemma}
\begin{proof}
Translate $U$ by $v$. This translates $X$ by $A^{-1}v$. Apply
$\tau$ at the outputs whose physical input changes. By
\eqref{prob} the posterior of each translated word then equals that
of its original. Summing preserves the identity for every prefix,
and taking ratios gives invariance of true surprisals. Translating
the syndrome by the check coordinates of $v$ carries extensions to
extensions. A translated uniform order is uniform. Induction through
the list steps and the terminal decision proves the two assertions
about success, since every syndrome difference has a preimage.
\end{proof}

\begin{example}[Why the order matters]
For $(U_1,U_2)=(X_1+X_2,X_2)$ suppose the second bit is frozen.
On an erasure channel observing only $X_1$ leaves the first bit
fair under the prefix metric. Imposing $U_2$ at the first cut
instead determines $U_1$ exactly. Symmetry alone cannot justify
moving a check to an earlier cut.
\end{example}

\subsection{Survival events}

A converse will only require the following condition in the
all-fair experiment. For each $t$ the decoder gives a list of
prefixes, as a function of observations, independent randomness,
the fixed design and the syndrome up to $t$. Success $E$ requires
the true prefix to belong to every such list. We can allow arbitrary
computational effort. We do not need the lists at different times to
be nested. To apply a converse in this experiment to a prescribed
syndrome we require that the success probability transfer to the
all-fair experiment, as it does by Lemma~\ref{symmetry}.

\begin{lemma}[Cost of an interval]\label{charge}
For a deterministic interval $D=[l,t]$ let
$f_D=|\cF\cap D|$. Under the survival condition with width at most
$L$, for $s\ge0$,
\begin{equation}\label{chargeeq}
 \PP(E,\ S_D>f_D+\log L+s)\le 2^{-s}.
\end{equation}
\end{lemma}
\begin{proof}
Condition on $Y$, the true prefix up to $l-1$ and the independent
coins. The earlier syndrome is already fixed. For each of at most
$2^{f_D}$ syndrome strings on $D$, the list at $t$ allows at most
$L$ continuations of the given prefix. A continuation in the tail
has conditional probability less than $2^{-f_D-s}/L$ by
\eqref{chain}. Here the probability is evaluated before revealing
the syndrome on $D$. Summing over the allowed strings and
continuations gives \eqref{chargeeq}.
\end{proof}

The lemma works for arbitrary deterministic causal constraints for
which the syndrome at $i$ is one bit determined by the word through
$i$. The symmetry reduction for a prescribed syndrome would require
separate justification in a nonlinear model.

\section{A variance bound for arbitrary coordinates}\label{variance}

A consequence of deleting one physical observation will control
many decoding intervals at once. For this section let $r$ be the
number of physical pairs and take \emph{any} invertible binary
linear transform. The order of the transformed bits is arbitrary
and fixed.

\begin{proposition}[Observation hiding]\label{hide}
For every deterministic subset $D$ and every real vector with
$|a_i|\le1$,
\begin{align}
 \Var S_D &\le 16r,\label{subvar}\\
 \Var\left(\sum_i a_i S_i\right)&\le64r.\label{signvar}
\end{align}
\end{proposition}
\begin{proof}
We detail the likelihood argument of
\cite[Lemma 4]{Eriksson} and \cite{PW}. Remove the $j$th
observation and denote the resulting transitions by $\rho_i$.
At the true word put
\[
 B_D=\sum_{i\in D}\log\frac{\pi_i}{\rho_i}.
\]
Every prefix of positive full mass also has positive reduced mass,
since the hidden coordinate is changed to a fair input in the
posterior product. For fixed observations, multiply the transitions
$\rho_i$ on $D$ and $\pi_i$ on the remaining positions. With
probability vectors at null parents this gives a probability law
on the full binary tree. On the support of the original posterior
its density relative to that posterior is $2^{-B_D}$. Consequently
\begin{equation}\label{replacement}
 \E(2^{-B_D}\mid Y)\le1 .
\end{equation}
There can be strict inequality if replacement assigns positive
mass to previously impossible words.

Multiplying all ratios instead gives
\[
 B_D+B_{D^c}=\log(2p_{X_j}(Y_j))\le1 .
\]
It follows by \eqref{replacement} on the two sets that
$\PP(|B_D|>1+s)\le 2\cdot 2^{-s}$ for $s\ge0$.
Integration gives
\[
 \E B_D^2 \le 1+\frac{4}{\ln 2}+\frac{4}{(\ln 2)^2}<16 .
\]

The reduced sum $S_D+B_D$ evaluated at the true bits is measurable
with respect to the other physical pairs. Indeed the reduced word
law is invariant under translating by the $j$th column of the
transform, which toggles just the hidden input. Each reduced
prefix mass is therefore unchanged at its translated argument.
This proves the assertion for the transitions as well.

Let $\mathcal H_j$ be generated by the first $j$ physical pairs.
For a square integrable random variable $V$ write
\[
 \Delta_j V=\E(V\mid\mathcal H_j)-\E(V\mid\mathcal H_{j-1}).
\]
Each binary surprisal is square integrable by the boundedness of
$t\log^2 t$ on $[0,1]$ with the zero convention. Independence of
the physical pairs gives $\Delta_j(S_D+B_D)=0$. Since $\Delta_j$
is an orthogonal projection in $L^2$,
\[
 \Var S_D=\sum_{j=1}^r\|\Delta_j S_D\|_2^2
          \le\sum_{j=1}^r\E B_D^2\le16r .
\]
Here each $B_D$ in the sum uses its own hidden coordinate.

Finally represent the coefficient $a_i$ as the integral on
$t\in(0,1)$ of
$\ind_{\{a_i\ge t\}}-\ind_{\{a_i\le-t\}}$.
The triangle inequality in centered $L^2$ gives a norm at most
$8\sqrt r$, proving \eqref{signvar}.
\end{proof}

\begin{remark}
The sign bound controls the covariance quadratic form on the
whole unit cube. Bounding its diagonal alone would cost a factor
comparable to the square of the number of coordinates for the
worst correlated vector. On the other hand the displayed bound
is of order $r$, even for a subset much smaller than $r$. That
feature will determine the lower threshold on the number of
useful groups.
\end{remark}

\subsection{Coordinate moments}

\begin{lemma}\label{compact}
Let $S$ be the posterior surprisal of a binary variable given any
observation, and fix $0<\delta<1/2$. There exist constants
$v_\delta>0$ and $C<\infty$ such that
\[
 \E|S-\E S|^3\le C,\quad
 v_\delta\le\Var S\le C\quad
    \text{if }\delta\le\E S\le1-\delta.
\]
The third-moment and upper variance bounds hold without the
restriction on the mean.
\end{lemma}
\begin{proof}
Let $p$ be the smaller posterior mass. For $a=1,2,3$, conditionally
on the observations the $a$th raw moment equals
\[
 p(-\log p)^a+(1-p)(-\log(1-p))^a .
\]
These functions extend continuously to $[0,1/2]$ and are bounded
there. Their integrals depend continuously on the law of $p$ in
the weak topology. The laws form a compact space. The restriction
on the first moment is closed. Zero variance would mean constant
surprisal. At $0<p<1/2$ there are two distinct possible values of
positive probability, so a law giving zero variance is supported at
$0,1/2$. The corresponding values of $S$ are respectively $0,1$.
They cannot be mixed to give a constant with the stated mean.
This proves positivity of the minimum.
\end{proof}

\section{Upward fluctuations at many cuts}

We first treat the joint fluctuation as a probability question.
Let $X$ be the centered vector of the realized surprisals on $j$
distinct positions of a length-$r$ experiment as in
Section~\ref{variance}. Assume that their individual means before
centering lie in $[\delta,1-\delta]$. Take $B$ independent copies
$X^{(1)},\ldots,X^{(B)}$. Coordinates of the same copy may be
dependent.

\begin{theorem}[Simultaneous fluctuations]\label{fluct}
For some $a_\delta,C_\delta>0$ the following estimate holds for
all $B\ge1$ and $1\le j\le r$:
\begin{equation}\label{flucteq}
 \PP\left\{
 \sum_{g=1}^j\left(\sum_{\nu=1}^B X^{(\nu)}_g\right)_+
 < a_\delta j\sqrt B
 \right\}
 \le C_\delta\left(\frac r{j^2}+\frac1{\sqrt B}\right).
\end{equation}
Here $x_+=\max(x,0)$.
\end{theorem}

\subsection{The Gaussian bound}

Put $\Sigma=\Cov X$ and let $Z$ be centered Gaussian with
covariance $\Sigma$. This includes singular covariance matrices.
Fix a smooth nonnegative function $\psi$ with compact support in
$(1,2)$, positive on an open subinterval and bounded above by $x_+$.
Set
\[
 F(x)=\frac1j\sum_{g=1}^j\psi(x_g).
\]
By Lemma~\ref{compact} every marginal standard deviation of $Z$
lies in a compact subinterval of $(0,\infty)$. Integrating the
one-dimensional Gaussian density over a closed interval where
$\psi$ is strictly positive yields a number $A_\delta>0$ with
$\E F(Z)\ge A_\delta$ uniformly over the experiment.

We claim that
\begin{equation}\label{poincare}
 \Var F(Z)\le \frac{64r}{j^2}\|\psi'\|_\infty^2 .
\end{equation}
Write $Z=AU$ with $AA\tr=\Sigma$ and $U$ standard Gaussian.
The Gaussian Poincar\'e inequality applied to $F(AU)$ gives
\[
 \Var F(Z)\le \E\left[\nabla F(Z)\tr\Sigma\nabla F(Z)\right].
\]
For completeness, for a smooth bounded function $h$ with bounded
derivatives, take independent standard Gaussians $U,V$ and set
$U_t=tU+\sqrt{1-t^2}V$. For $0<t<1$, differentiating
$\E[h(U)h(U_t)]$ gives
\[
 \sum_i\E\left[
 h(U)\partial_i h(U_t)
 \left(U_i-\frac{tV_i}{\sqrt{1-t^2}}\right)\right].
\]
Integration by parts in $U_i$ and $V_i$ cancels the terms involving
$\partial_{ii}h(U_t)$. The remainder is
$\E[\nabla h(U)\cdot\nabla h(U_t)]$, bounded above by
$\E|\nabla h(U)|^2$. Integrate from zero to one using continuity
at both endpoints. This proves the inequality for the functions
needed here, including $h=F\circ A$.

For any deterministic vector $w$,
\[
 w\tr\Sigma w\le64r\|w\|_\infty^2
\]
by extending $w$ by zero to all $r$ positions and applying
\eqref{signvar}. This deterministic bound can be evaluated at each
gradient separately, so no independence of the gradient and the
Gaussian vector is needed. It gives \eqref{poincare}.

\subsection{Replacing the independent copies}

Take $\chi:\R\to[0,1]$ smooth, equal to one on
$(-\infty,A_\delta/2]$ and zero on $[3A_\delta/4,\infty)$.
For $H=\chi\circ F$ the third directional derivative satisfies
\begin{equation}\label{third}
 |D^3H(x)[v,v,v]|
 \le C_\delta\,j^{-1}\sum_{g=1}^j |v_g|^3 .
\end{equation}
To see this, let $m_i=j^{-1}\sum_g |v_g|^i$.
The three terms in the chain rule are bounded by constants times
$m_1^3,m_1m_2,m_3$ respectively. H\"older's inequality bounds each
by $m_3$. All derivatives of the two scalar test functions used
here are bounded independently of the dimensions.

\begin{proof}[Proof of Theorem~\ref{fluct}]
Let $Z^{(\nu)}$ be independent copies of $Z$, independent also of
the $X^{(\nu)}$. Replace $X^{(\nu)}/\sqrt B$ by
$Z^{(\nu)}/\sqrt B$ in the normalized sum one term at a time.
Condition on the other terms. In the Taylor expansion of $H$ about
their sum the constant, first-order and second-order terms agree
in conditional expectation by equality of the first two moments.
The absolute difference due to the remainders is at most
\[
 \frac{C_\delta}{B^{3/2}j}
 \sum_{g=1}^j(\E|X_g|^3+\E|Z_g|^3)\le C'_\delta B^{-3/2}.
\]
We have used \eqref{third} on the full line segment of each
replacement. Summing $B$ times and using Gaussian stability gives
\[
 \E H\left(B^{-1/2}\sum_\nu X^{(\nu)}\right)
 \le \E H(Z)+C'_\delta B^{-1/2}.
\]
By \eqref{poincare} and Chebyshev's inequality,
$\E H(Z)\le C''_\delta r/j^2$. On the event in
\eqref{flucteq} with $a_\delta=A_\delta/2$, the average of
$\psi$ on the normalized sum is at most $A_\delta/2$.
Thus $H$ is one on that event. This proves the bound.
\end{proof}

An advantage of the averaged test is that $B$ may tend to infinity
arbitrarily slowly, or be a sufficiently large constant at a given
confidence level. No comparison of $j$ with a power of $B$ occurs.
In particular the proof avoids a multivariate approximation for
the whole orthant of successful decoding outcomes.

\section{From fluctuations to a signed rate gap}\label{budget}

Consider an ordered transform on $N=rB$ bits. Suppose there are
$j$ disjoint intervals indexed by $g\in\cJ$, each of length $B$,
such that the vector of centered interval surprisals has the law
used on the left of \eqref{flucteq} before taking positive parts.
Write $S(g)$ for its uncentered interval sum, $\mu_g=\E S(g)$
and $f_g$ for the number of checks in that interval.
These hypotheses will follow from the wiring of the transform.

\begin{proposition}[Frozen-bit budget]\label{account}
Fix $0<e<1$ and a coordinate entropy margin $\delta>0$ as in
Theorem~\ref{fluct}. For all sufficiently large $j/\sqrt r$ and
$B$, depending only on $\delta,e$, every decoder satisfying the
survival condition with $\PP(E)\ge1-e$ obeys
\begin{equation}\label{accountbound}
 N(I-R)\ge a_\delta j\sqrt B-C_e j(1+\log L)-C_e\sqrt N.
\end{equation}
In particular for constants $K_1,K_2$ depending on $\delta,e$,
\begin{equation}\label{cleanbudget}
 j\ge K_1\sqrt r,\quad B\ge K_2(1+\log L)^2
 \ \Longrightarrow\
 N(I-R)\ge \tfrac12a_\delta j\sqrt B .
\end{equation}
\end{proposition}
\begin{proof}
Write $d_g=f_g-\mu_g$. Retain the intervals with $d_g\ge0$ and
call the complement of their union $D_0$. Partition $D_0$ into
maximal consecutive intervals. There are at most $j+1$.
Form a collection $\cD$ consisting of \emph{all} $j$ original
intervals and these complementary intervals. The collection can
have overlaps, or even repetitions, which cause no difficulty.
Every choice so far is deterministic.

Define
\[
 A_*=\sum_{D\in\cD}(S_D-f_D-\log L)_+.
\]
By integrating Lemma~\ref{charge} and using linearity,
\[
 \E[\ind_E A_*]\le (2j+1)/\ln 2 .
\]
Two deterministic inequalities are
\begin{align}
 \sum_{g\in\cJ}(S(g)-\mu_g)_+
 &\le \sum_{g\in\cJ}(d_g)_++j\log L+A_*,\label{pos}\\
 f_{D_0}-\E S_{D_0}
 &\ge S_{D_0}-\E S_{D_0}-(j+1)\log L-A_* .\label{comp}
\end{align}
The first follows by writing each summand before taking its
positive part as $d_g+\log L+(S(g)-f_g-\log L)$.
For the second sum the excess over the budget on each complementary
interval and then drop negative excesses.

Set $\eta=(1-e)/4$. Theorem~\ref{fluct} makes the failure
probability of the fluctuation lower bound at most $\eta$.
By \eqref{subvar} applied to the full length,
\[
 \PP\{S_{D_0}-\E S_{D_0}<-4\sqrt{N/\eta}\}\le\eta .
\]
Finally $\PP(E,\ A_*>(2j+1)/(\eta\ln2))\le\eta$.
Hence there is an outcome in $E$ satisfying all three bounds.
The crucial deterministic identity is
\begin{equation}\label{identity}
 N(I-R)=\sum_{g\in\cJ}(d_g)_++f_{D_0}-\E S_{D_0}.
\end{equation}
Indeed the retained intervals and $D_0$ partition all positions,
and \eqref{conservation} gives the total entropy. Evaluate
\eqref{pos} and \eqref{comp} at the chosen outcome. Using
\eqref{identity} gives \eqref{accountbound}, charging $A_*$ twice.
The ratio of the last term to $j\sqrt B$ is $C_e\sqrt r/j$.
Increasing the two thresholds yields \eqref{cleanbudget}.
\end{proof}

\subsection{Variable widths and side information}

The following extension measures costs only along successful
histories. It allows a prefix-free transcript as side information.
For a related use of history-dependent coding in a counting argument
see Arellano \cite[Section 4]{Arellano}. We use the elementary Kraft
inequality \cite{CT}.

Allow a message $M$ computed using the whole input and observations.
Conditional on the observations and independent decoder coins, the
possible messages lie in a prefix-free family of binary strings.
All timing and stopping information seen by the decoder must be
included in the code. At cut $t$ the list may depend on this message,
the observations, the coins and the syndrome through $t$.
Write $L_t$ for its size rounded up to at least one.

\begin{proposition}\label{advice}
In the all-fair experiment, put
\[
 b_* =1+\max_{1\le t\le N}
 \E\big[\ind_E(|M|+\log L_t)\big].
\]
Then \eqref{accountbound} and \eqref{cleanbudget} hold with
$b_*$ replacing $1+\log L$, after adjustment of the constants.
\end{proposition}
\begin{proof}
Repeat the conditioning of Lemma~\ref{charge}. For each message $m$
and each syndrome on $D=[l,t]$, let $\ell$ be the determined list
size with the stated rounding. At most $\ell$ continuations can
succeed. Each satisfying
\[
 S_D>f_D+|m|+\log\ell+s
\]
has probability less than $2^{-f_D-|m|-s}/\ell$ before revealing
the syndrome or the message. Its joint probability with that message
is bounded by the same number, even for a randomized message.
Summing over these continuations, the $2^{f_D}$ possible syndromes
and finally all messages gives an upper bound $2^{-s}$ by Kraft's
inequality. Thus
\[
 \E[\ind_E(S_D-f_D)_+]\le b_*-1+1/\ln2 .
\]
Replace $A_*$ by the sum of $(S_D-f_D)_+$, dropping the explicit
width terms in \eqref{pos} and \eqref{comp}. The same Markov bound
with this new expectation proves the result.
\end{proof}

For a prescribed code this conclusion needs a success and cost
comparison with the all-fair experiment. There is no restriction on
using future information inside the message, provided that the
decoder is charged for it. Counting a message only by its nominal
contents while allowing an uncharged stopping time would invalidate
the prefix-free sum.

\section{Binary polarization and the interior moment}\label{interior}

We turn to the tree generated by
\[
 (X_1,X_2)\longmapsto (X_1+X_2,X_2).
\]
For a binary input memoryless symmetric (BMS) channel $V$ use two
independent copies. The first transformed bit with both observations
defines $V^-$. The second with the first bit revealed as well
defines $V^+$. The channels inherit symmetry, since a change in
an input bit is implemented by a translation of physical inputs
and the corresponding involution on outputs.

For a function of a channel write
\[
 T u(V)=\tfrac12(u(V^-)+u(V^+)).
\]
Let $x=I(V)$, $v(V)=x(1-x)$, so $M_m=T^mv(W)$.
We will need more than the fact that $M_m$ goes to zero. A
positive proportion of this small quantity must come from a
fixed interior range, uniformly at large depths.

\subsection{Posterior bias and the two branches}

Let $D$ be the absolute difference between the two posterior masses.
If $p$ denotes the smaller mass, $D=1-2p$. Write $h_2$ for binary
entropy. The expansion
\begin{equation}\label{series}
 1-h_2((1-t)/2)
 =\sum_{\nu\ge1}c_\nu t^{2\nu},\qquad
 c_\nu=\frac{1}{(\ln2)2\nu(2\nu-1)}
\end{equation}
follows by expanding the logarithmic derivative and integrating
from zero. Monotone convergence as $t\uparrow1$ gives
$\sum c_\nu=1$. The signed bias of a parity is the product of
the two signed biases, by conditional independence. Hence, putting
$s_\nu=\E D^{2\nu}$,
\[
 x=\sum_\nu c_\nu s_\nu,\qquad
 x^-=\sum_\nu c_\nu s_\nu^2,\qquad x^++x^-=2x .
\]
Jensen's inequality and $0\le s_\nu\le1$ give
$x^2\le x^-\le x$. The two children are symmetrically placed
around $x$, with displacement at most $x(1-x)$. Therefore
\begin{equation}\label{slow}
 \tfrac34v\le Tv=v-(x-x^-)^2\le v,\qquad
 \tfrac34M_m\le M_{m+1}\le M_m .
\end{equation}
In particular no moment used here vanishes at a finite depth.

Use the Bhattacharyya parameter $z=\E\sqrt{1-D^2}$.
We record all endpoint comparisons used below:
\begin{align}
 z^2&\le 1-x\le z,\label{hz}\\
 c_1(1-z)&\le x\le 2(1-z),\label{iz}\\
 z^+&=z^2,\qquad z\sqrt{2-z^2}\le z^-\le 2z-z^2.
 \label{zz}
\end{align}
For the lower bound in \eqref{hz}, \eqref{series} gives
$x\le \E D^2$, so $1-x\ge\E(1-D^2)\ge z^2$.
The bounds \eqref{iz} follow from
$c_1\E D^2\le x\le\E D^2$ and
$1-\sqrt{1-D^2}\le D^2\le 2(1-\sqrt{1-D^2})$.

Here is one proof of the upper bound in \eqref{hz}. Write
$t=\tanh u$, $u\ge0$. As a function of $u$,
\[
 \sqrt{1-t^2}-h_2((1-t)/2)
 =\frac{1}{\cosh u}
 -\frac{\ln(2\cosh u)-u\tanh u}{\ln2}.
\]
Its derivative has the sign of $u/\ln2-\sinh u$.
The ratio $\sinh u/u$ increases from one to infinity. The
difference is zero at $u=0$, increases and then decreases to
zero at infinity. Averaging proves the desired inequality.

For $z^+$, conditional on the revealed parity, the two
observations are independent observations of the same bit up to
a fixed input flip. The Bhattacharyya integral
$\int\sqrt{dV_0\,dV_1}$ equals $z$, is unchanged by the flip
and multiplies for independent observations. For $z^-$ put
$A_i=\sqrt{1-D_i^2}$ for the two independent biases. Then
\[
 z^-=\E\sqrt{A_1^2+A_2^2-A_1^2A_2^2}.
\]
The integrand is convex separately in the two variables, being
the norm of an affine vector in either. Two applications of
Jensen give the lower bound. Its square is at most
$(A_1+A_2-A_1A_2)^2$, with difference
$2A_1A_2(1-A_1)(1-A_2)$. This gives the upper bound.

\subsection{An endpoint estimate}

Define a second function, with value zero at both endpoints,
\begin{equation}\label{fdef}
 f(V)=\frac{\sqrt{1-z}}{(1+\log(1/z))^2},\qquad 0<z<1.
\end{equation}
The weak logarithmic decay at the good endpoint allows a later
threshold as small as a negative power of blocklength.

\begin{lemma}\label{comparef}
For every fixed nontrivial $W$, for all sufficiently large $m$,
\[
 T^m f(W)\le C M_m
\]
with an absolute constant $C$. There exists an absolute
$\delta\in(0,1/2)$ such that
\begin{equation}\label{mass}
 \E[I_m(1-I_m)\ind_{\{\delta\le I_m\le1-\delta\}}]
 \ge M_m/2
\end{equation}
at all such large depths, increasing the starting depth if needed.
\end{lemma}
\begin{proof}
As $z\downarrow0$, \eqref{zz} puts $z^-/z$ between two
positive bounded constants, so $f(V^-)/f(V)\to1$.
The plus ratio tends to $1/4$. As $z\uparrow1$,
$1-z^-\le1-\sqrt{1-(1-z^2)^2}=O((1-z)^2)$,
while $1-z^+=(1-z)(1+z)$. Thus
\[
 \lim_{z\downarrow0} Tf/f=5/8,\qquad
 \lim_{z\uparrow1} Tf/f=1/\sqrt2 .
\]
Both estimates are uniform over channels of the given parameter.
Choose $1/\sqrt2<q<3/4$. On any closed interior subinterval
of the $z$ range, \eqref{hz} and \eqref{iz} bound $v$ below.
As $f\le1$ we conclude that $Tf\le qf+C_0v$ for all channels,
including the degenerate endpoints.

Iterating and then using \eqref{slow} yields
\[
 T^mf(W)\le q^mf(W)+C_0\sum_{i=0}^{m-1}q^i M_{m-1-i}
 \le q^mf(W)+\frac{C_0 M_m}{3/4-q}.
\]
Since $M_m\ge(3/4)^m v(W)$, the first term is at most $M_m$
eventually. This proves the comparison.

At the good endpoint $v\le z$, while at the bad endpoint
$v\le2(1-z)$. Consequently $v/f$ tends to zero at both.
Equations \eqref{hz} and \eqref{iz} ensure that approaching either
capacity endpoint forces approach to the corresponding $z$
endpoint. Choose $\delta$ such that $v\le f/(2C)$ outside the
specified capacity interval. The comparison just proved bounds
the excluded contribution by $M_m/2$.
\end{proof}

Two useful consequences are
\begin{align}
 \#\{g:\delta\le I_g\le1-\delta\}&\ge 2\cdot 2^m M_m,
 \label{many}\\
 \E\left[\sqrt{I_m}\,\ind_{\{z_m\ge 2^{-t}\}}\right]
 &\le C'(1+t)^2 M_m\qquad (t\ge0).\label{square}
\end{align}
Here $g$ ranges over all depth-$m$ nodes and $z_m$ denotes the
branch parameter. The first bound uses $v\le1/4$. For the second,
$\sqrt x\le\sqrt{2(1-z)}$ and the denominator in \eqref{fdef}
is at most $(1+t)^2$ on the indicated event. The square root in
\eqref{square} is useful when charging redundancy in proportion
to a standard deviation.

\section{Proof of the binary converse}\label{binarylower}

\subsection{Joint representation of the intervals}

At length $N$ write the physical vector in two consecutive rows
of length $N/2$. Apply the binary matrix to each column, then
transform each row recursively, with all positions of the first
row preceding those of the second. We use this ordering throughout.
After $m$ levels the intermediate array has $r=2^m$ rows and
$B=N/r$ columns. The first $m$ stages act independently in these
columns. The rest of the transform acts separately and invertibly
within each row.

\begin{lemma}\label{copies}
Write $S(g)$ for the sum of final surprisals in the interval
occupied by row $g$. There is a joint identity
\begin{equation}\label{copyeq}
 (S(g):1\le g\le r)
 =\sum_{\nu=1}^B (S_g^{(\nu)}:1\le g\le r)
\end{equation}
where the vectors on the right are independent copies of the
ordered surprisal vector at length $r$. In particular
$\E S(g)=B(1-I_g)$.
\end{lemma}
\begin{proof}
Let $V_{g,\nu}$ denote the intermediate bits, and let
$Y^{(\nu)}$ be the observations in column $\nu$ before these
stages. The column experiments are independent, since they
involve disjoint physical positions. Given all observations and
all earlier final rows we can invert those rows to recover the
earlier $V_{g',\nu}$ in each column. The joint posterior of the
current intermediate row is then the product of its single-column
posteriors. Inverting or applying the remaining bijection within
this row leaves the probability at the realized row unchanged.
By the chain rule its negative logarithm is $S(g)$. The same column
experiments give this identity for every $g$ on the same sample
space. The mean follows by the definition of the synthesized channel
in each column.
\end{proof}

\begin{remark}
For a fixed intermediate depth, a row is independent across
columns before its last transform conditional on the appropriate
past. Two rows share observations. The identity does not provide
independence across rows, which is why Theorem~\ref{fluct} was
formulated for dependent coordinates of a vector.
\end{remark}

\subsection{Choosing the earlier depth}

Use $\delta$ from Lemma~\ref{comparef} and select all its
interior rows at depth $m$. Their number $j$ satisfies
\[
 \frac{j}{\sqrt r}\ge 2\sqrt r\,M_m
 \ge 2v(W)\left(\frac{3}{2\sqrt2}\right)^m .
\]
The base exceeds one. Choose $m_0$ large enough that
\eqref{many} and the first threshold of \eqref{cleanbudget} hold
at every $m\ge m_0$.

Let $B$ be the smallest power of two at least $K_2 b^2$,
increasing $K_2$ to at least one if necessary. Take $\kappa>0$
small enough that $2K_2\kappa^2\le 2^{-m_0}$. Then for
$b\le\kappa\sqrt N$ we have
\[
 m=n-\log B\ge m_0,\qquad m\le m(b),\qquad
 B<2K_2 b^2 .
\]
By Lemma~\ref{copies} and Proposition~\ref{account},
\[
 N(I-R)\ge \tfrac12a_\delta j\sqrt B
     \ge a_\delta\,\frac{N M_m}{\sqrt B}.
\]
As $M_m\ge M_{m(b)}$, this proves the first inequality of
\eqref{static}. For the ordinary decoder transfer the success
probability by Lemma~\ref{symmetry}. The same proof using
Proposition~\ref{advice} proves
\begin{equation}\label{advcon}
 I-R\ge c\, M_{m(b_*)}/b_*
 \qquad (b_*\le\kappa\sqrt N)
\end{equation}
under the conditions of that proposition.

This choice of depth also explains the small constant at the upper
edge of the width range. At $b$ of order $\sqrt N$ the depth used
for the interior rows can remain bounded. A sufficiently small
constant guarantees enough rows for the probability estimate.
An unrestricted constant does not follow from this proof.

\section{Static achievability for every width}\label{staticupper}

There is a slight issue with transferring an upper bound from SC
to larger widths. Extra paths can change which comparisons a path
must win. We use a single information set defined by a reliability
threshold, with a sufficient event that works for every width.

\begin{proposition}\label{upperstatic}
At length $N=2^n$, select as information positions all leaves
with $z_i\le e/N^2$ and use static frozen values elsewhere.
Every width $L\ge1$ has block error at most $e$. The resulting
rate satisfies
\[
 I-R\le C_e(1+n)^2 M_n
\]
for all sufficiently large $n$.
\end{proposition}
\begin{proof}
In the all-fair experiment, condition at cut $t$ on the observations
and the frozen values through $t$. Let $p_*$ be the largest
posterior mass of a prefix under this conditioning. Its MAP error
averaged over the conditioning is at most the error of SC through
$t$. Under a correct previous prefix, the SC bit decision agrees
with the local MAP decision at that prefix. To avoid conditioning
on previous success, couple to a decision at the \emph{true} past
using the same tie coins. The first wrong bit must also be wrong
in this latter experiment. For a binary posterior with smaller
mass $p$ the conditional error is $p\le\sqrt{p(1-p)}$. Averaging
and using the first-error union bound gives
\[
 \E(1-p_*)\le \tfrac12\sum_{\substack{i\le t\\i\in\cI}}z_i.
\]
The comparison is valid since the rule through $t$ is a function
of the specified conditioning and independent coins, and the
comparison with the bit errors is averaged in the all-fair law.

If there is a unique maximum, the true prefix fails to be that
unique maximum with probability $1-p_*$. In a tie for the maximum,
$p_*\le1/2$, so the probability of failure of uniqueness is at
most $2(1-p_*)$ in both cases. Summing over all cuts bounds the
probability of any such failure by
\[
 N\sum_{i\in\cI} z_i\le e.
\]
Whenever the true prefix is the unique maximum at every cut it
survives inductively at each width. Indeed it is among the
extensions of the surviving true parent and has the greatest
score even among all consistent prefixes. It is also output at
the end. Apply Lemma~\ref{symmetry}.

For the rate use $(1/N)\sum_i c_i=I$. The contribution from
selected positions to $I-R$ is nonpositive. Hence
\[
 I-R\le \E\left[I_n\ind_{\{z_n>e/N^2\}}\right]
 \le C'(1+2n+\log(1/e))^2 M_n
\]
by \eqref{square}.
\end{proof}

Together with inclusion of static designs among dynamic ones,
this proves all of \eqref{static}. In particular the ordinary
list-scaling assertion is independent of the larger-width
construction below.

\subsection{A width-independent refinement}

The logarithm in the endpoint function can be adjusted.
For any fixed $\rho>1$ replace the denominator in \eqref{fdef}
by $(1+\log(1/z))^\rho$. The endpoint ratio at zero is then
$(1+2^{-\rho})/2<3/4$ and the other ratio is unchanged.
Repeating the proof yields, for every $\rho>1$,
\[
 G_n^{\rm st}(L,e)\le C_{\rho,e}(1+n)^\rho M_n .
\]
The constant and the starting depth need not be uniform as
$\rho\downarrow1$. This refinement illustrates the role of
the factor $3/4$ in \eqref{slow}.

\section{Random triangular checks and prefix competition}\label{competition}

We now construct dynamic codes. For clarity we first give a
criterion for an arbitrary ordered binary transform. It separates
the random choice of checks from all probabilistic estimates on
the channel. The key is to count competitors by the first bit at
which they depart from the true prefix.

\subsection{The ensemble}

Fix $\cI$ deterministically. Independently for every $i\in\cF$
choose the row $(a_{ij}:j<i)$ uniformly on $\F^{i-1}$. Take the
all-fair experiment independently of these rows and define
$d_i$ by \eqref{checks} at its realized $U$. The syndrome so
obtained remains uniform conditional on the rows. Equivalently
one could first choose the rows, then a uniform syndrome and then
uniform independent information coordinates.

In the analysis we condition on $(U,Y)$ \emph{before} choosing
the rows. This is useful because the prefix scores are then fixed.
The induced syndrome depends on the rows, but testing whether a
competitor satisfies it is a homogeneous equation on the difference
of the two words.

For $1\le l\le t$ let
\[
 D(l,t)=[l,t],\qquad
 Q(l,t)=S_{[l,t]}-f_{[l,t]} .
\]
For $l\in\cI$ put
\[
 \omega_l=1-2^{-S_l}.
\]
This factor is the conditional probability of the opposite bit
at the true past. It can be very small even when the number of
possible later competitors is large.

\begin{lemma}[First divergence]\label{diverge}
Let $K_t$ count all prefixes different from $U_{\le t}$ that
satisfy the checks through time $t$ and have score at least that
of $U_{\le t}$. Conditional on $(U,Y)$,
\begin{equation}\label{expectK}
 \E_{\rm rows} K_t\le
 \sum_{\substack{l\le t\\l\in\cI}}\omega_l\,2^{Q(l,t)} .
\end{equation}
\end{lemma}
\begin{proof}
A first divergence cannot occur at a check. Fix $l\in\cI$ and
a candidate prefix that first diverges there. Checks before $l$
are automatic. At every check $i$ in $(l,t]$ its difference
from the true word through $i-1$ is nonzero. The dot product of
that difference with the independent uniform row is a fair bit,
whatever difference the two prefixes have at $i$. Thus the
probability of passing all checks is $2^{-f_{[l,t]}}$.
This reasoning fixes the entire candidate string before sampling
rows. It does not require independence between candidates.

The total posterior mass of prefixes first diverging at $l$,
before imposing any checks, is
$P_{l-1}(U_{<l}\mid Y)\omega_l$. Each competitive prefix takes
at least $P_t(U_{\le t}\mid Y)$ of this mass. The number of such
prefixes is therefore at most $\omega_l 2^{S_{[l,t]}}$ by
\eqref{chain}. Multiplication by the check probability and
summation prove \eqref{expectK}.
\end{proof}

It is important that the random rows can involve positions in
earlier blocks. Restarting the random equations at every block
boundary would change their passing probability for a competitor
whose only differing bit is before the boundary.

\begin{proposition}[A criterion for path and decision errors]\label{criterion}
For any event $\mathcal T$ determined by $(U,Y)$, suppose there
are bounds $A,D$ such that on $\mathcal T$,
\begin{align}
 \sum_{\substack{l\le t\\l\in\cI}}
 \omega_l 2^{Q(l,t)} &\le A\qquad(1\le t\le N),\label{pathbound}\\
 \sum_{l\in\cI}\omega_l 2^{Q(l,N)}&\le D.\label{lastbound}
\end{align}
Some fixed choice of the binary rows has block error, at every
fixed syndrome, at most
\begin{equation}\label{totalerr}
 \PP(\mathcal T^c)+NA/L+D .
\end{equation}
\end{proposition}
\begin{proof}
If $K_t<L$ at each cut the true path is retained inductively,
regardless of ties. If also $K_N=0$, the terminal decision is
correct. Conditional on $(U,Y)\in\mathcal T$, the union bound and
Markov's inequality over the rows give the last two terms of
\eqref{totalerr}. Outside $\mathcal T$ charge one. Averaging gives
a deterministic choice with this error under a uniform syndrome.
For this choice apply Lemma~\ref{symmetry}.
\end{proof}

For a very reliable group the contribution of a divergence near
the end may be negligible because of $\omega_l$ rather than a long
sequence of checks. Dropping that factor in \eqref{lastbound}
would require a substantially different terminal construction.

\subsection{Two complementary types of concentration}

For a general subset $D$ of bits, without regard to any block
structure,
\begin{equation}\label{kraft2}
 \E[2^{S_D-|D|}\mid Y]\le1 .
\end{equation}
Indeed replace just the transitions on $D$ by the fair
probability vector, exactly as for \eqref{replacement}. The
resulting mass on the true support is at most one. In particular
\begin{equation}\label{allfrozen}
 \PP(S_D-|D|>s)\le 2^{-s}.
\end{equation}
This one-sided estimate is strongest for positions all of which
are checked. The set $D$ can be disconnected and must be specified
before observing the sample.

For a block carrying information we need a bound relative to its
\emph{mean}. We derive a tail estimate that becomes small with
capacity close to zero. A bound independent of capacity would
lose the factor $M_{m(b)}$ when summing over the many almost
useless branches.

\section{Interval estimates within a binary subtree}\label{tails}

\begin{lemma}[A capacity-sensitive exponential moment]\label{bern}
Let $S$ be the posterior surprisal at a fair binary input to a
channel with fair-input information $x=1-\E S$. For an absolute
$C$ and $0\le\lambda\le\lambda_0$ with absolute $\lambda_0>0$,
\[
 \E\exp\{\lambda(S-\E S)\}\le \exp(C x\lambda^2).
\]
\end{lemma}
\begin{proof}
Fix $0<\lambda_0<\ln2$. We first claim
\begin{equation}\label{weighted}
 \E[(S-1)^2\exp(\lambda_0|S-1|)]\le C_0 x .
\end{equation}
Conditional on the posterior masses $p,1-p$, the left integrand
after expectation over the realized bit is
\[
 \sum_{u\in\{p,1-p\}}^{\!*}
 u\bigl(\log(2u)\bigr)^2
       \exp\{\lambda_0|\log(2u)|\}.
\]
The star counts both masses even when equal. This quantity extends
continuously at $p=0,1$, because $u^{1-\lambda_0/\ln2}\log^2 u$
tends to zero as $u\downarrow0$. When $|1-2p|\le1/2$ the mean
value theorem bounds each logarithm by $C|1-2p|$. On the
complement the continuous expression is bounded and
$|1-2p|^2\ge1/4$. Hence it is at most a constant times
$(1-2p)^2$ on the whole interval. The first term of
\eqref{series} gives \eqref{weighted}.

The scalar inequality
$e^w\le1+w+\tfrac12 w^2 e^{|w|}$
now gives
\[
 \E\exp(\lambda(S-1))\le 1-\lambda x+C x\lambda^2
 \le \exp(-\lambda x+C x\lambda^2).
\]
Multiplication by $\exp(\lambda x)$ proves the claim.
\end{proof}

\begin{corollary}\label{bern2}
For a sum $Z$ of independent posterior surprisals with respective
fair-input informations $x_i$, write $A=\sum_i x_i$. For each
$u\ge1$,
\[
 \PP\{Z-\E Z>C_1(\sqrt{Au}+u)\}\le e^{-u}
\]
with an absolute $C_1$.
\end{corollary}
\begin{proof}
The log moment generating function is bounded by $CA\lambda^2$.
For $A>0$ use $\lambda=\min(\lambda_0,\sqrt{u/(CA)})$.
Then $CA\lambda^2\le u$ and $2u/\lambda$ is at most
$C_1(\sqrt{Au}+u)$. For $A=0$ the surprisals are constant.
\end{proof}

\subsection{One event for all intervals}

Choose any intermediate depth $m$ and write $B=2^{n-m}$.
Use the word \emph{block} for a whole depth-$m$ row of final
positions. Write $x_g$ for its node capacity and
\[
 A_g=Bx_g=\sum_{i\in g}c_i .
\]
The equality follows by applying Lemma~\ref{copies} to the
mean of its surprisal. For an interval $D$ put $C(D)=\sum_{i\in D}c_i$.

An aligned dyadic interval of length $a$ starts at $1+ja$ for an
integer $j\ge0$ and has $a$ a power of two. Such an interval is a
whole row at depth $n-\log a$. Thus \emph{its total surprisal}
is a sum of $a$ independent binary surprisals by
Lemma~\ref{copies}. Their aggregate fair-input information is
$C(D)$. There is no corresponding assertion for the individual
final bits inside the row.

\begin{lemma}\label{dyadic}
With probability at least $1-2N\exp(-10n)$, simultaneously in
all depth-$m$ blocks $g$ and all nonempty intervals $D\subset g$,
\begin{equation}\label{local}
 S_D-\E S_D\le H_g,\qquad
 H_g=C_2(n\sqrt{A_g}+n^2),
\end{equation}
where $C_2\ge1$ is absolute, for $n\ge1$.
\end{lemma}
\begin{proof}
Apply Corollary~\ref{bern2} with $u=10n$ to each of the fewer
than $2N$ nodes of the full dyadic tree. Use a union bound.
Decompose $D$ into maximal aligned dyadic intervals it contains.
At any given scale there are at most two, since an interval whose
sibling is also contained would not be maximal. More explicitly,
the parent of each maximal interval, except for the whole root,
must extend beyond one of the two endpoints of $D$.
Thus at most $2(n+1)$ pieces occur. Summing the bounds over the
pieces, their capacities add to $C(D)\le A_g$. Cauchy--Schwarz
gives
\[
 C_1\left(\sqrt{2(n+1)10n\,A_g}+2(n+1)10n\right),
\]
which is bounded by the right side of \eqref{local}.
\end{proof}

\subsection{The two endpoints}

Fix the depth before looking at the channel realization. Call a
block \emph{reliable} if its node parameter $z_g$ satisfies
$z_g\le N^{-24}$. Let $J_{\rm rel}$ be the union of these blocks.
As $1-x_g\le z_g$,
\[
 \E S_{J_{\rm rel}}\le N^{-23}.
\]
By Markov's inequality,
\begin{equation}\label{reliable}
 S_{J_{\rm rel}}\le N^{-12}
 \quad\text{except on a set of probability at most }N^{-11}.
\end{equation}
Consequently all positions in reliable blocks can be left as
information positions with a negligible contribution from
$\omega_l$ at the final decision. This conclusion concerns their
first-divergence terms. Its use also needs control of later
intervals, given below.

At the other end choose a deterministic union $J_{\rm fr}$ of
blocks on which every bit will be checked. By \eqref{allfrozen}
and a union bound over the at most $N^2$ possible intervals, except
on a set of probability at most $N^{-6}$,
\begin{equation}\label{fr}
 S_{D\cap J_{\rm fr}}-|D\cap J_{\rm fr}|\le 8n
 \quad\text{for all intervals }D.
\end{equation}
All these blocks together cost $8n$ in the bound for any one
interval. This use of a disconnected set is essential. Applying
the same bound to every block separately would cost $8n$ times
the number of such blocks.

\section{Scheduling the dynamic checks}\label{schedule}

\subsection{A deterministic rounding rule}

Reliable blocks have no checks. For each other block $g$ define
\begin{equation}\label{reserve}
 T_g=\lceil 3H_g+24n\rceil,\qquad
 k_g=\max(0,\lfloor A_g\rfloor-T_g).
\end{equation}
The blocks with $k_g=0$ among these form $J_{\rm fr}$.
Call the rest \emph{active}. For an active block $g$ beginning
at position $a$, define
\[
 B_g(t)=\left\lfloor\sum_{i=a}^t c_i\right\rfloor,\qquad
 B_g(a-1)=0.
\]
The increments are zero or one. Mark as information positions the
first $k_g$ unit increments. All remaining positions are checks.
The construction ignores how the bits would be decoded in the
future. It reserves the last $T_g$ unit increments, rather than
removing positions at the start of the block.

\begin{lemma}[Local rate accounting]\label{round}
In an active block $g$, every interval $D\subset g$ satisfies
\[
 |\cI\cap D|-C(D)\le1 .
\]
For a suffix $D$ starting at an information position, and also
for the complete block,
\[
 |\cI\cap D|-C(D)\le1-T_g .
\]
\end{lemma}
\begin{proof}
The number of unit increments in $D=[l,t]$ is
$B_g(t)-B_g(l-1)$. This differs from $C(D)$ by less than one in
absolute value. Keeping only some increments gives the first claim.
In a suffix starting at a kept increment every one of the $T_g$
discarded increments is still present before discarding. The
same is true of the full interval. Subtract them.
\end{proof}

For any interval $D$ use the decomposition
\begin{equation}\label{decomp}
 S_D-f_D=S_D-\E S_D+|\cI\cap D|-C(D).
\end{equation}
On the event of Lemma~\ref{dyadic}, the excess in an active block
is at most $H_g+1$ on every interval. It is at most $-24n$ on a
whole block or on a suffix starting at a kept position, since
$H_g\ge1$ and \eqref{reserve} leaves sufficient room.

\subsection{All cuts and the final decision}

Let $\mathcal T$ be the intersection of \eqref{local},
\eqref{reliable} and \eqref{fr}, for the deterministic sets just
constructed. Its probability tends to one uniformly in the chosen
depth. Write
\[
 H_{\max}=C_2(n\sqrt B+n^2).
\]

\begin{lemma}\label{allcuts}
On $\mathcal T$, if $l\in\cI$ and $l\le t$,
\begin{align}
 Q(l,t)&\le H_{\max}+8n+2,\label{arbitrarycut}\\
 Q(l,N)&\le -16n+1\quad\text{if $l$ lies in an active block},
 \label{finalactive}\\
 \omega_l\,2^{Q(l,N)}&\le 2N^{-4}
 \quad\text{if $l$ lies in a reliable block}.\label{finalrel}
\end{align}
\end{lemma}
\begin{proof}
The contributions of all reliable positions add to at most
$N^{-12}$ by nonnegativity. The fully checked blocks together
contribute at most $8n$ by \eqref{fr}. For the active blocks,
each whole block contributes at most $-24n$. If the starting
block is active and the interval runs past it, its suffix has this
same negative allowance by the condition on $l$. This leaves at
most one partial active interval to charge $H_{\max}+1$, namely the
one ending at $t$. This argument also covers an interval contained
within the starting block. It gives \eqref{arbitrarycut}.

When $t=N$ there is no partial ending block apart from a possible
initial suffix. If the start is active that suffix alone contributes
at most $-24n$, proving \eqref{finalactive}.
If the start is reliable then $Q(l,N)\le8n+1$, and
$\omega_l\le(\ln 2) S_l\le N^{-12}$. This gives
\eqref{finalrel}.
\end{proof}

A point of this proof is the asymmetry between path pruning and
the final decision. One partial active block can use nearly the
whole width budget in \eqref{arbitrarycut}. Its cost is absent
from the final comparison because of the suffix guarantee.

\begin{proposition}\label{randomerror}
For all sufficiently large $n$ and each choice of depth satisfying
\[
 \log L\ge H_{\max}+14n+2 ,
\]
the rounded design has a deterministic choice of triangular rows
with block error at most $e$ for every fixed syndrome.
\end{proposition}
\begin{proof}
Lemma~\ref{allcuts} allows
\[
 A=N\,2^{H_{\max}+8n+2},\qquad
 D=N(2^{-16n+1}+2N^{-4})
\]
in Proposition~\ref{criterion}. Then $NA/L\le N^{-4}$ and
$D\le4N^{-3}$. Together with the estimate on $\mathcal T^c$
this tends to zero uniformly. The chosen rows can depend on
$W,N,L$, with the syndrome fixed afterwards.
\end{proof}

\section{The dynamic rate and its consequences}

\subsection{Summing the rounding cost}

\begin{lemma}\label{roundcost}
For $m$ sufficiently large depending only on $W$, the design
of Section~\ref{schedule} satisfies
\[
 I-R\le C n^4 M_m/\sqrt B .
\]
\end{lemma}
\begin{proof}
The redundancy relative to the synthesized capacities in a
reliable block is $A_g-B\le0$. In any other block it is
\[
 A_g-k_g\le\min\{A_g,T_g+1\}.
\]
For $A_g\le1$ it is at most $\sqrt{A_g}$. For $A_g>1$ the
second term is at most $C n^2\sqrt{A_g}$ by \eqref{local} and
\eqref{reserve}. Thus in both cases the cost is at most
$C n^2\sqrt B\sqrt{x_g}$.
Sum and divide by $N$. The $2^m$ equally likely nodes give
\[
 I-R\le\frac{C n^2}{\sqrt B}\,
    \E[\sqrt{I_m}\,\ind_{\{z_m>N^{-24}\}}].
\]
Equation \eqref{square} with $t=24n$ proves the claim.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
Only \eqref{dynamic} is left. Take a large absolute constant $D_0$.
If $b\le D_0 n^2$, the static bound already gives
\[
 G_n^{\rm dyn}(L,e)\le
 C'_e n^4 M_{m(b)}/b .
\]
For larger $b$ take $B$ to be the greatest power of two at most
$(b/(D_0 n))^2$, so
\[
 \frac{b}{\sqrt2 D_0n}<\sqrt B\le\frac{b}{D_0n}.
\]
With $D_0$ sufficiently large, $H_{\max}\le2C_2 b/D_0$ and
$b-1\ge H_{\max}+14n+2$ at all sufficiently large lengths.
As $b\le\kappa\sqrt N$ with $\kappa\le1$, this is an admissible
block size dividing $N$. The depth $m=n-\log B$ tends uniformly
to infinity, since $N/B\ge(D_0n)^2$. Also $m\ge m(b)$.

Proposition~\ref{randomerror}, Lemma~\ref{roundcost} and monotonicity
of $M_m$ give
\[
 G_n^{\rm dyn}(L,e)\le C' n^5 M_{m(b)}/b .
\]
This proves \eqref{dynamic}.
All constructions used the same prefix likelihoods as the
converse. The random choice of rows establishes existence of a
deterministic code at each length.
\end{proof}

\subsection{Strict gain without a limiting exponent}

The interpolation in Corollary~\ref{interpolate} was conditional
on an asymptotic power law. There is also a comparison that needs
no convergence. Define $\gamma=\log(4/3)<1/2$.

\begin{corollary}\label{gain}
For $1\le b\le\kappa\sqrt N$ and all large $n$,
\begin{equation}\label{gainratio}
 \frac{G_n^{\rm dyn}(L,e)}{G_n^{\rm st}(1,e)}
 \le C n^5 b^{-(1-2\gamma)} .
\end{equation}
In particular if $b=N^{\theta+o(1)}$ with $0<\theta<1/2$,
the dynamic construction improves on the optimal static SC gap
by at least a positive power of $N$.
\end{corollary}
\begin{proof}
By \eqref{slow},
\[
 M_{m(b)}\le (4/3)^{n-m(b)}M_n\le (4/3)b^{2\gamma}M_n .
\]
Use the upper estimate just proved and the converse for $L=1$.
\end{proof}

This is a gain for a joint change of width and frozen constraints.
It leaves open the corresponding large-width upper bound for the
original static class. Conversely, dynamic checks without increased
width cannot change the exponent, by Corollary~\ref{small}.

\begin{corollary}[Budget needed for a power gain]
Suppose $M_n=N^{-\beta+o(1)}$ and a family in the all-fair model
of Proposition~\ref{advice} has success probability at least $1-e$
and gap at most $N^{-\beta-\xi+o(1)}$, $\xi>0$. Then
\[
 b_*\ge N^{\min\{\xi/(1-2\beta),\,1/2\}-o(1)}.
\]
\end{corollary}
\begin{proof}
By \eqref{slow}, $0\le\beta\le\gamma<1/2$. If the claimed bound
fails, choose a subsequence with $\log b_*/n$ converging to
$\theta$ strictly below the displayed minimum. Then
$b_*\le\kappa\sqrt N$ eventually along it and $m(b_*)$ grows
linearly in $n$. Substituting the asymptotic for $M_{m(b_*)}$ in
\eqref{advcon} gives a gap at least
$N^{-\beta-(1-2\beta)\theta+o(1)}$, a contradiction.
\end{proof}

\subsection{Why an interval condition is natural}

The upper and lower arguments use opposite forms of a common
constraint. For the lower argument an interval carrying too much
surprisal makes survival unlikely. For the upper argument, an
interval with moderate surprisal limits the number of competitors
sharing the correct past. A suffix ending at the final decision
needs the stronger condition that competitors have negligible
total count in expectation.

For example, suppose the channel is an erasure channel. Conditional
on the erasures, the physical inputs with nonzero posterior mass
form an affine space, uniform on its points. Each consecutive
conditional bit is either free or determined. Then $S_D$ is an
integer counting undetermined positions under the true past.
In this case $\omega_l$ vanishes for a determined position.
A path cannot first diverge with positive likelihood there. The
weights $\omega_l$ in \eqref{expectK} implement the same
observation without an erasure assumption.

More explicitly, suppose $H$ is the vector subspace of differences
of physical words compatible with the observations, and $\operatorname{pr}_t$
denotes projection onto the first $t$ coordinates.
For $D=[l,t]$,
\[
 S_D=\dim\operatorname{pr}_t(AH)
       -\dim\operatorname{pr}_{l-1}(AH).
\]
This follows because the fibers of a linear projection on a uniform
affine space have equal size. It exhibits the subtraction that
would be lost by testing only the last cut.

For this channel the two children of capacity $x$ have capacities
$x^2$ and $2x-x^2$. Thus the difference between consecutive
moments is exactly
\[
 M_m-M_{m+1}=\E[(I_m(1-I_m))^2].
\]
In particular, \eqref{mass} bounds that difference below by
$\delta(1-\delta)M_m/2$ for all sufficiently large $m$.
The same identity need not hold for another BMS channel, since
the parity-channel inequality can be strict.

\section{Varying the binary kernel}\label{trees}

We now analyze codes in which the transform itself can change
between nodes. The model is chosen so that the information seen
at a group boundary has an exact description in terms of the
descendant channels. The arity bound $K$ is held fixed during
the blocklength limit.

\subsection{The class of trees}

A node receives a vector of size $a$. If $a=1$ it is a leaf.
Otherwise choose a divisor $k$ of $a$ with $2\le k\le K$ and an
ordered invertible binary matrix $A$ of order $k$. Write the
vector as $k$ consecutive rows of size $a/k$. Apply $A$ to every
column. The children are the resulting rows, in order, with a
recursively chosen tree in each. All output positions of a
child precede those of the next child. The original channel is
used independently $N$ times. A design may depend on $N,W$ and
the target but is fixed before transmission. There is no arbitrary
permutation of coordinates between nodes.

At a single step take $k$ fair physical bits and observe their
independent channel outputs. The synthesized input is one
coordinate of their vector after multiplication by $A$. Its
observations consist of all outputs and the earlier coordinates
of the multiplied vector. Translating the physical word by the
inverse image of a coordinate vector flips the indicated input
and preserves all other transformed bits. The output involution
implements this flip. Thus each synthesized channel is BMS,
including possible endpoint channels.

Under the full tree, the channel at a node of size $a$ is used in
$a$ independent copies when complete earlier sibling subtrees are
revealed. This is a statement about the experiment consisting of
the node bits and their side information. It follows by induction:
earlier siblings can be inverted, then each column of the parent
uses disjoint copies of the parent experiment. In Section~\ref{prune}
we give the stronger joint description needed for simultaneous
fluctuations in nodes at different depths.

\subsection{Exponent convention}

Fix a positive integer width budget $L_N$ satisfying
\[
 1+\log L_N=N^{o(1)}.
\]
Let $\mu_K(W,e)$ be the infimum of $u>0$ such that there is a
sequence of admissible lengths tending to infinity, with designs
and codes as above, having error at most $e$, width at most $L_N$
and
\[
 I(W)-R_N\le C N^{-1/u}.
\]
Allow dynamic checks in this definition. One may instead restrict
to static checks, require lengths $K^h$ at every sufficiently large
integer $h$, or require the same kernel throughout at order $K$.
We will obtain the same first correction in all those cases.
In the achievability direction it is important that width one is
allowed. The all-width static estimate of Section~\ref{staticupper}
was for the original binary kernel.

Use $\Phi$ for the standard normal distribution function and put
\begin{equation}\label{gaussconst}
 G=\int_{\R}\sqrt{\Phi(t)(1-\Phi(t))}\,dt .
\end{equation}

\begin{theorem}[Tree converse]\label{treethm}
For every $0<a<\ln G$, all sufficiently large $K$, every fixed
nontrivial $W$ and every fixed $e\in(0,1)$,
\begin{equation}\label{treelower}
 \mu_K(W,e)\ge\frac{1}{1/2-a/\ln K}.
\end{equation}
More precisely, at every sufficiently large admissible length
each successful code satisfies
\[
 N(I(W)-R_N)\ge N^{1/2+a/\ln K-o(1)}
\]
where the vanishing loss is uniform over the designs with the fixed
budget. This converse also applies to survival at all cuts.
\end{theorem}

\begin{corollary}[Using the fixed-kernel theorem of Peng and Wu]
\label{treeupper}
With the achievability theorem of \cite{PW},
\[
 \mu_K(W,e)=2+\frac{4\ln G+o(1)}{\ln K}.
\]
The assertion remains true with the restrictions described above,
as well as on taking the supremum of the exponents over fixed
nontrivial BMS channels.
\end{corollary}

The proof proceeds in three steps. A binomial vector controls
the child entropies for one node. Next we construct a positive
potential in a fixed interior range that increases fast enough
under every allowed split. Finally a common row size produces
enough simultaneous fluctuations for the list bound.

\section{Comparing child entropies with erasures}\label{erase}

\subsection{Information at a biased prior}

Let a BMS channel $V$ have fair-input information $c$ and
entropy $x=1-c$. For prior $\PP(X=1)=t$ let $I_t(V)$ denote its
mutual information. The following comparison is familiar from
the theory of binary symmetric-output channels \cite{GNSW}.
We prove the precise direction needed here.

\begin{lemma}\label{prior}
For all $t\in[0,1]$,
\[
 I_t(V)\le c\,h_2(t).
\]
\end{lemma}
\begin{proof}
Let $Q$ be the fair output law and $D_s=p_0-p_1$ the signed
posterior bias under that law. Its distribution is symmetric.
The two conditional output laws have densities $1+D_s,1-D_s$
relative to $Q$. Both divergences to $Q$ equal $c$ in bits,
by symmetry and the formula for mutual information. If $Q_t$
is the output law at prior $t$, subtracting the logarithmic
density of $Q_t$ gives
\[
 c=I_t(V)+D_{\rm KL}(Q_t\Vert Q).
\]
By symmetry the last term is the mean of the even part of
$(1+u)\log(1+u)$ at $u=(1-2t)D_s$. This even part is
$1-h_2((1-u)/2)$. Thus \eqref{series} gives
\[
 D_{\rm KL}(Q_t\Vert Q)
 =\sum_{\nu\ge1} c_\nu (1-2t)^{2\nu}\E D_s^{2\nu}.
\]
For two decreasing bounded sequences $a_i,b_i$ and probability
weights $c_i$, the difference between the weighted mean of their
product and the product of their weighted means is
\[
 \tfrac12\sum_{i,j}c_i c_j (a_i-a_j)(b_i-b_j)\ge0 .
\]
Apply this to the two sequences in the divergence sum. Their
means are $1-h_2(t)$ and $c$. This proves the lemma.
\end{proof}

The right side is exactly the information of an erasure channel
of capacity $c$ at the same prior. The prior comparison can be
made conditionally after all other channel outputs and a function
of the physical inputs have been revealed. We will use this even
though the physical input bits may themselves become dependent
under that conditioning.

\subsection{Majorization for a single split}

For a node of entropy $x$ and arity $k$ define the decreasing
vector
\[
 q_i=\PP\{\Bin(k,x)\ge i\},\qquad 1\le i\le k .
\]
Write $x_i$ for the ordered child entropies. Recall that a
decreasing vector majorizes another vector if at each index its
partial sum dominates the sum of that many largest coordinates of
the other vector, with equality at the full length.

\begin{proposition}[Binomial comparison, after Peng and Wu]
\label{major}
The vector $q$ majorizes $(x_i)_{i=1}^k$. Consequently for every
continuous concave $f$ on $[0,1]$,
\[
 \sum_{i=1}^k f(x_i)\ge\sum_{i=1}^k f(q_i).
\]
\end{proposition}
\begin{proof}
Choose the indices of $h$ largest $x_i$ and let $T$ be the
corresponding subvector of $AX$ in its original order. Let $Y$
be all physical outputs at this split. The sum of these $h$
entropies is bounded by $H(T\mid Y)$ since dropping earlier bits
outside the chosen set can only increase conditional entropy.
Uniformity of the transformed vector and the chain rule give
\begin{equation}\label{erid}
 H(T\mid Y)=h-I(X;Y)+I(X;Y\mid T).
\end{equation}
Switch one physical channel at a time to an erasure channel of
capacity $1-x$. The middle term is unchanged by the independent
fair inputs. To compare the last term, first take the information
from the unchanged outputs and then from the switched coordinate
given those outputs and $T$. At this last step the conditional
information about the whole input equals that about the individual
physical bit, since the coordinate channel is independent of the
remaining data given its input. Lemma~\ref{prior} applies for
every induced prior. The last term therefore cannot decrease.

After switching every coordinate, with $J$ erasures the possible
input vectors form a uniform affine space of dimension $J$. The
image determining $T$ has dimension at most $\min(h,J)$. Hence
\[
 H(T\mid Y)_{\rm original}\le
 \E\min(h,J)=\sum_{i=1}^h q_i.
\]
For $h=k$ both totals are $kx$ by the chain rule.

For the concavity claim, for any real $s$ the sum of
$(x_i-s)_+$ is the maximum over $h$ of the largest $h$-term
sum minus $hs$, including $h=0$. It is thus no larger than the
corresponding sum for $q$. Continuous piecewise affine concave
functions are affine functions minus nonnegative combinations of
these positive parts. Uniform approximation by linear interpolation
gives the general case.
\end{proof}

\section{A potential for all arities}\label{potential}

We need the same function at a binary split and at a split of
the largest allowed order. An asymptotic for a single order would
leave room for a design alternating between orders and entropy
ranges. This section proves the uniform inequality.

\subsection{A strict triangle inequality}

For a square integrable real random variable $D$, the threshold
indicators $J_t=\ind_{\{D\ge t\}}$ have centered $L^2$ norms
$\sqrt{\PP(D\ge t)\PP(D<t)}$. For a standard normal $D$, their
integral is finite, by the Gaussian tail estimate. We have
\[
 D-\E D=\int_{\R}(J_t-\E J_t)\,dt
\]
in $L^2$, as is seen by integrating on $[-M,M]$ and letting the
truncation increase. For two distinct finite thresholds the
centered indicators are not collinear. The covariance is strictly
less than the product of the two norms, since the events are nested
and the middle region and the two outer regions all have positive
probability. Integrating over pairs of thresholds is justified by
integrability of the product of norms. We obtain
\[
 1=\Var D<G^2.
\]
In particular $0<\ln G<\infty$.

For a nonnegative integer variable $J$ given by a nondegenerate
binomial with at least two trials or a positive-mean Poisson
variable, the same reasoning gives
\begin{equation}\label{strict}
 \sum_{i\ge1}\sqrt{\PP(J\ge i)\PP(J<i)}
 >\sqrt{\Var J}.
\end{equation}
The first two centered indicators already have strict triangle
inequality. In the Poisson case, the factorial moment bound
$\PP(J\ge i)\le(\E J)^i/i!$ ensures convergence of the series of
norms. Thus no uniform estimate on the strict gap for all possible
Poisson means is assumed.

\subsection{The uniform inequality}

Fix real numbers $0<a<a'<\ln G$. For $K$ large set
\begin{equation}\label{powers}
 \alpha=\tfrac12+\frac a{\ln K},\qquad
 p=\tfrac12+\frac {a'}{\ln K}\le\tfrac35 .
\end{equation}
For this section write $v(x)=x(1-x)$ and
\begin{equation}\label{potentialdef}
 f_K(x)=\min\{v(x)^p,\ K^4 x,\ K^4(1-x)\}.
\end{equation}
Each function in this minimum is concave. The hypograph of the
minimum is the intersection of their hypographs, so $f_K$ is
concave. The linear pieces near both endpoints will permit a
positive cutoff later.

\begin{proposition}\label{uniform}
For all sufficiently large $K$, simultaneously for every
$2\le k\le K$ and $0<x<1$, the binomial tails at $(k,x)$ satisfy
\begin{equation}\label{uniformeq}
 \sum_{i=1}^k f_K(q_i)>k^\alpha f_K(x).
\end{equation}
\end{proposition}

\begin{proof}
Reflection replaces the tail vector by its reversed complement.
By symmetry of $f_K$ it suffices to take $x\le1/2$.
Write $y=kx$ and $f=f_K$.

\smallskip
\noindent\textbf{Very small mean.}
Suppose $y\le K^{-1}$. We have $\sum_i q_i=y$ and $q_i\le y$.
For $0\le u\le y$,
\[
 f(u)\ge (1-y)\min\{u^p,K^4u\}.
\]
The minimum on the right without the factor is concave and
vanishes at zero. Its value at $u$ is at least $u/y$ times its
value at $y$. Hence
\[
 \sum_i f(q_i)\ge (1-y)\min\{y^p,K^4 y\}
 \ge (1-y)k^p f(x).
\]
The logarithm of the ratio of this last coefficient to $k^\alpha$
is bounded below by
\[
 \ln(1-1/K)+(a'-a)\frac{\ln2}{\ln K},
\]
which is positive for all sufficiently large $K$.

\smallskip
\noindent\textbf{Small mean outside the linear range.}
Take $K^{-1}\le y\le c$ for a sufficiently small absolute $c<1/2$.
A union bound with the second inclusion-exclusion term gives
$q_1\ge y-y^2/2$. Also
\[
 q_2\ge {k\choose2}x^2(1-x)^{k-2}
 \ge \tfrac14 y^2(1-y)\ge y^2/8 .
\]
For both arguments $u=q_1,q_2$ we have
$1/(8K^2)\le u\le1/2$. Hence
$u^{p-1}\le\sqrt8 K$ and the power term is the minimum for large
$K$. Using $q_i\le y$ gives
\begin{align*}
 f(q_1)&\ge y^p(1-y/2)^p(1-y)^p\ge y^p(1-2y),\\
 f(q_2)&\ge(y^2/16)^p .
\end{align*}
Since $16^{-p}y^{p-1}\ge16^{-3/5}y^{-2/5}$, decreasing $c$
makes the sum strictly greater than $y^p$, uniformly in the stated
range. Finally $k^\alpha f(x)\le k^p x^p=y^p$.

\smallskip
\noindent\textbf{Positive bounded mean.}
Suppose there are failures for a sequence $K\to\infty$ with
$y\ge c$. If a subsequence has bounded $y$, take a further
subsequence on which $y\to y_0\ge c$ and $k$ is constant or tends
to infinity. In the first case the laws converge to a binomial
of order $k$ and parameter $y_0/k\in(0,1/2]$. In the second they
converge to $\Pois(y_0)$, by taking the limit in each fixed
binomial probability. In both cases the variances $kv(x)$
converge to the variance of the limiting variable $J$.

For each fixed positive index, the tail probability converges to
that of $J$, extending the binomial vector by zeros. Since $p\to1/2$
and $K^4\to\infty$, the nonzero limiting interior terms give
\[
 \liminf\sum_i f_K(q_i)\ge
 \sum_{i\ge1}\sqrt{\PP(J\ge i)\PP(J<i)} .
\]
This uses finite partial sums followed by monotone convergence.
But $k^\alpha f_K(x)\le(kv(x))^p\to\sqrt{\Var J}$.
This contradicts \eqref{strict}.

\smallskip
\noindent\textbf{Diverging mean.}
We are left with $y\to\infty$. Then
$\sigma=\sqrt{kv(x)}\ge\sqrt{y/2}\to\infty$. The standardized
binomial converges in distribution to a standard normal.
For example, after division by $\sigma$ the independent centered
Bernoulli summands have total variance one and absolute values at
most $1/\sigma$. Thus the Lindeberg condition holds
\cite{Billingsley}.

For each fixed $M>0$, uniformly over indices with
$|t_i|\le M$, $t_i=(i-kx)/\sigma$, the tails converge to
$1-\Phi(t_i)$ in the sense that the maximum absolute difference
tends to zero. This follows by bracketing on a finite mesh using
monotonicity and continuity of the limit. The distinction between
$\ge i$ and $>i-1$ introduces a mesh shift $1/\sigma$ only.
Both ends of the binomial support are eventually outside the
fixed window, since both $kx/\sigma$ and $k(1-x)/\sigma$ tend
to infinity.

On this window the probabilities stay away from zero and one,
so the linear pieces of $f_K$ disappear and the power tends
uniformly to $1/2$. Riemann summation gives
\[
 \liminf \frac{1}{\sigma}\sum_i f_K(q_i)
 \ge\int_{-M}^M\sqrt{\Phi(t)(1-\Phi(t))}\,dt .
\]
Letting $M$ tend to infinity gives a lower bound $G$. On the
other hand,
\[
 \frac{k^\alpha f_K(x)}{\sigma}
 \le k^{\alpha-1/2}v(x)^{p-1/2}
 \le \exp(a)<G .
\]
This also contradicts failure. The four regimes exhaust all
possible sequences, proving \eqref{uniformeq}.
\end{proof}

\subsection{Removing the endpoint layers}

The function used to count useful nodes must vanish near the
endpoints. Directly truncating a concave function at zero can
destroy concavity. We therefore apply majorization before cutting
off the function.

\begin{lemma}\label{cutoff}
Fix $K$ large enough for Proposition~\ref{uniform} and fix the
initial entropy $x_0=1-I(W)\in(0,1)$. There exists $\eps>0$ for
which
\[
 F(x)=(f_K(x)-\eps)_+
\]
is positive at $x_0$, supported in a closed subinterval of
$(0,1)$, and satisfies at every allowed node
\begin{equation}\label{pot}
 \sum_{i=1}^k F(x_i)\ge k^\alpha F(x).
\end{equation}
\end{lemma}
\begin{proof}
Choose $\rho>0$ so small that $f_K(x)=K^4x$ for
$0\le x\le K\rho$. This is possible because $p<1$.
If $x\le\rho$ then every $x_i\le kx\le K\rho$.
On this segment $F$ is convex, so Jensen at the equal-weight
mean $x$ gives $\sum_iF(x_i)\ge kF(x)$. Reflection gives the
same conclusion at $x\ge1-\rho$ using
$\sum_i(1-x_i)=k(1-x)$.

On $[\rho,1-\rho]$ the continuous difference in
\eqref{uniformeq} has a strictly positive minimum for each
allowed $k$, and there are finitely many orders. Write $s>0$ for
their common minimum. By Proposition~\ref{major},
$\sum_i f_K(x_i)\ge k^\alpha f_K(x)+s$ there.
Passing to $F$ costs at most $K\eps$ on the left, and does not
increase the right. Choose $\eps<\min(s/K,f_K(x_0))$. Continuity
and the endpoint values give the support claim.
\end{proof}

\section{Extracting a family of equal-size intervals}\label{prune}

A fixed depth need not correspond to a fixed size in a variable
tree. Even groups of equal size can have different ancestors.
We first obtain a common size by a stopping rule. We then show
that this family has the joint distribution required in
Proposition~\ref{account}.

\subsection{Stopping by size}

Attach to a node of size $A$ and entropy $x$ the mass
$A^\alpha F(x)$ of Lemma~\ref{cutoff}. At a split its children
have total mass
\[
 (A/k)^\alpha\sum_{i=1}^k F(x_i)\ge A^\alpha F(x).
\]
Fix an integer $D\ge1$ and assume $N\ge KD$. Along each branch
stop at the first node of size strictly less than $KD$. The
parent had size at least $KD$ and the split had order at most
$K$. Thus every stopped size is in $[D,KD)$ and the intervals
partition the final word.

Since $F\le1$, if there are $J$ positive-mass stopped nodes then
\[
 J(KD)^\alpha\ge N^\alpha F(x_0).
\]
There are fewer than $KD$ possible sizes. Some size $B$ occurs
among the positive-mass nodes with multiplicity
\begin{equation}\label{jointcount}
 j\ge F(x_0)\frac{N^\alpha}{(KD)^{1+\alpha}} .
\end{equation}
All of these nodes have entropy in $[\delta,1-\delta]$ for some
$\delta>0$ depending only on $W,K,a,a'$.

\subsection{A common collection of independent copies}

\begin{lemma}[Pruning at unequal depths]\label{pruned}
Take any collection of disjoint node intervals of a deterministic
tree as above, all of the same size $B$. Their joint interval
surprisals are the sums, over $B$ independent copies of one ordered
length-$N/B$ experiment, of the coordinate surprisals on a
corresponding set of positions. A selected coordinate in that
experiment has the entropy of its node.
\end{lemma}
\begin{proof}
Retain as internal nodes just the strict ancestors of selected
nodes. Keep all children of each retained internal node. A child
with no selected descendant is a terminal node, even if the original
tree continued there. Every selected node is terminal. When the
selection is nonempty the root size is a multiple of $B$, since
the child size divides the parent size at each split.
At every retained split at least one child contains a selected node
or is selected itself. The size of this child is a multiple of $B$.
All siblings have that same size. Hence every terminal size, and
every row stride at a retained split, is divisible by $B$.

Number the coordinates from zero. Each retained column operation
mixes indices differing by multiples of $B$. It uses the same
matrix in each column. After grouping by residue modulo $B$,
the truncated transform consists of $B$ identical transforms:
divide the size at each retained node by $B$, keeping the same
matrices, and leave the terminal vectors in order. The physical
experiments on the residues are independent. This gives an
invertible ordered transform of length $N/B$ on each residue.

Inverting the original remaining transformations on earlier
terminal nodes shows that their revealed final rows are equivalent
to the corresponding complete terminal vectors of the truncated
transform. For a selected terminal node there is exactly one
entry of each residue. Given the observations and all earlier
terminal vectors, its intermediate posterior factors over the
residues, with the usual earlier-coordinate conditioning within
each copy. The remaining transformation inside this selected node
is a bijection. Conditional mass at the realized row is therefore
the product of those $B$ coordinate masses. Taking negative
logarithms gives the claimed joint representation.

The entropy at one such coordinate is the entropy of the channel
obtained by the ordered child operations along its path. Indeed
the revealed earlier terminal vectors include the invertible
images of all earlier sibling rows on that path, and no later
ones. The recursive channel description thus applies unchanged.
\end{proof}

\begin{example}
Suppose the root of size $12B$ splits in two. One child of size
$6B$ splits directly into six rows of size $B$. The other splits
into three rows of size $2B$, of which just one splits further
into two selected rows of size $B$. The unused rows of size
$2B$ can be inverted as complete vectors when they precede a
selected row. They occupy two coordinates in each reduced
length-$12$ experiment. Requiring all terminal intervals to have
size $B$ would gratuitously constrain the splits on these unused
rows.
\end{example}

\subsection{Proof of the tree results}

\begin{proof}[Proof of Theorem~\ref{treethm}]
Fix $a'$ strictly between $a$ and $\ln G$, then $K$ and $W$.
The entropy margin from the cutoff is fixed. Take
\[
 D=\left\lceil K_2(1+\log L_N)^2\right\rceil
\]
with $K_2$ as in Proposition~\ref{account}, increased if necessary.
Then $D=N^{o(1)}$. For all sufficiently large admissible $N$,
the stopping rule applies. By \eqref{jointcount}, there are
$j\ge N^{\alpha-o(1)}$ selected groups with common size
$D\le B<KD$. In particular, with $r=N/B$,
\[
 \frac{j}{\sqrt r}\ge N^{\alpha-1/2-o(1)}\longrightarrow\infty.
\]
Lemma~\ref{pruned} supplies the required joint law, so
\eqref{cleanbudget} gives
\[
 N(I-R_N)\ge \tfrac12 a_\delta j\sqrt B
 \ge N^{\alpha-o(1)} .
\]
All constants and the loss are independent of the tree once
$W,K,e,a,a'$ and the width schedule are fixed. If an eventual
upper bound $C N^{-1/u}$ holds on any sequence, the last inequality
forces $1/u\le1-\alpha$. This gives \eqref{treelower}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{treeupper}]
For the lower bound expand
\[
 (1/2-a/\ln K)^{-1}=2+\frac{4a}{\ln K}
                      +O_a((\ln K)^{-2}).
\]
Take the lower limit of $(\mu_K(W,e)-2)\ln K$ first, then let
$a\uparrow\ln G$. The same lower bound holds on every more
restricted design class.

For the reverse bound we specify exactly the imported result.
The large fixed kernels theorem of Peng and Wu \cite{PW} supplies,
for every sufficiently large $K$, one ordered invertible binary
matrix of size $K$ with SC exponent at most
\begin{equation}\label{import}
 \frac{\ln K}{\tfrac12\ln K-\ln(G+\delta_K)},\qquad
 \delta_K=O(K^{-1/4}(\ln K)^{3/2}).
\end{equation}
The same matrix works for each fixed nontrivial BMS channel and
fixed error target, with an information set chosen for the channel
and length. Their matrix acts on the fair physical bits, so their
encoder is its inverse, as here. Repeating it at every node gives
admissible lengths $K^h$ and width one uses no dynamic checks.
For any exponent parameter strictly above \eqref{import} their
eventual estimate is available by the infimum definition.
Since $\delta_K=o(1)$, the right side is
$2+(4\ln G+o(1))/\ln K$. This proves the upper bound.
The pointwise upper bound is common to the channels, so their
supremum of exponents satisfies it as well.
\end{proof}

There is no assertion of a common starting length over channels
approaching the perfect or useless endpoints. The order of limits
also cannot be reversed in the argument. At fixed $K$ the exponent
$\alpha$ is strictly larger than $1/2$, which makes
$j/\sqrt r$ diverge. This reasoning gives no uniform estimate for
an arbitrary sequence $K=K(N)$.

\section{Larger lists on trees of bounded arity}\label{extension}

The grouping argument gives a further quantitative bound when the
width budget grows faster. Counting all integers in $[D,KD)$ in
\eqref{jointcount} loses a power of $D$. There is more structure:
every stopped size is a product of allowed orders. This observation
lets the tree converse retain its exponent at polynomial values of
$b$. We also give a construction for an arbitrary fixed tree with
a specified set of stopping nodes.

\begin{theorem}[Power budgets]\label{polybudget}
Use the hypotheses on $a,K,W,e$ of Theorem~\ref{treethm}.
Let $b=1+\log L_N\le N^{1/2-\eta}$ for some fixed $\eta>0$.
With $\alpha=1/2+a/\ln K$, for all sufficiently large admissible
lengths every design with successful causal survival satisfies
\begin{equation}\label{polypower}
 I(W)-R_N\ge
 c\,\frac{N^{\alpha-1}}{b^{2\alpha-1}(1+\log N)^{K-1}} .
\end{equation}
The constant can depend on the fixed parameters. The inequality
holds as well with $b_*$ for the advice model at the same budget.
\end{theorem}
\begin{proof}
Use the cutoff of Lemma~\ref{cutoff} and stop at size below
$KD$ with $D=\lceil K_2 b^2\rceil$ as before. The number of
different stopped sizes is at most
\[
 H=(1+\lfloor\log N\rfloor)^{K-1}.
\]
Indeed any subtree can be followed down a branch to a leaf of
size one. The initial size of the subtree is the product of the
arities encountered on this branch. Each arity in $2,\ldots,K$
occurs at most $\lfloor\log N\rfloor$ times. Different
multiplicity vectors may yield the same product, which is harmless.

The positive-mass count now gives a common size $B\in[D,KD)$
with
\[
 j\ge \frac{N^\alpha F(x_0)}{H(KD)^\alpha}.
\]
Therefore
\[
 \frac{j}{\sqrt{N/B}}\ge
 \frac{F(x_0)}{HK^\alpha}
        \left(\frac ND\right)^{\alpha-1/2}.
\]
The right side grows without bound, since $N/D$ is bounded below
by a constant times $N^{2\eta}$ and $H$ is polylogarithmic for
fixed $K$. Apply Lemma~\ref{pruned} and \eqref{cleanbudget}.
We obtain $N(I-R_N)\ge cN^\alpha D^{1/2-\alpha}/H$,
which gives \eqref{polypower}. The only use of the width was
in choosing $D$ for Proposition~\ref{account}, so the version
with advice follows from Proposition~\ref{advice}.
\end{proof}

\begin{corollary}
If $b=N^{\theta+o(1)}$ with $0\le\theta<1/2$, then for every
$a<\ln G$ with $a>0$ and all sufficiently large fixed $K$,
\[
 I(W)-R_N\ge
 N^{-1/2+(1-2\theta)a/\ln K-o(1)} .
\]
\end{corollary}
\begin{proof}
Choose $0<\eta<1/2-\theta$ in Theorem~\ref{polybudget}.
The polylogarithm contributes $o(1)$ to the power at fixed $K$.
\end{proof}

This last bound is a converse for varying trees and larger lists.
The fixed-kernel SC bound \eqref{import} on its own does not match
the $\theta$ dependence.

\subsection{A rate bound for a chosen partition}

In a fixed deterministic tree let $\mathcal P$ be a collection
of nodes whose final intervals partition the word. For $g$ in
the collection write $B_g$ for size, $x_g$ for capacity and $z_g$
for Bhattacharyya parameter. Put $s=1+\lceil\log N\rceil$,
and $B_{\max}=\max_{g\in\mathcal P}B_g$.

\begin{proposition}\label{partition}
For a fixed arity cap $K$, if
\[
 \log L\ge C_K(s\sqrt{B_{\max}}+s^2),
\]
there is a dynamic linear design with error tending to zero and
\[
 I(W)-R\le
 \frac{C_K s^2}{N}
 \sum_{\substack{g\in\mathcal P\\ z_g>N^{-24}}}
                 \sqrt{B_g x_g}.
\]
The constants are independent of the shapes of the subtrees.
\end{proposition}
\begin{proof}
For an arbitrary node its whole surprisal is a sum of as many
independent single-bit surprisals as its size, by
Lemma~\ref{pruned} applied to one interval. A tree with no
unary nodes has fewer than $2N$ nodes. Apply Corollary~\ref{bern2}
on the whole tree with $u=10s$. The probability of any failure
is at most $2N\exp(-10s)$.

An interval within $g$ decomposes into at most $2Ks+1$ whole
descendant intervals. To see this, at each level only the paths
containing the two boundaries can require further subdivision.
From each such parent at most $K$ children are emitted as complete
pieces, and every path has at most $\log N$ splits. The resulting
pieces are disjoint. Their capacities add to at most $B_g x_g$.
Cauchy--Schwarz gives the analogue of \eqref{local} with
\[
 H_g=C'_K(s\sqrt{B_g x_g}+s^2).
\]
The reliable-block bound remains unchanged since $\sum B_g=N$.
For the fully checked blocks use \eqref{fr} with $8s$.
Choose the same schedule \eqref{reserve} with $A_g=B_g x_g$
and $24s$ in place of $24n$. Rounding still applies on every
interval, and an active suffix starting at an information bit
contributes at most $-24s$.

At any cut one partial block now costs at most
$C'_K(s\sqrt{B_{\max}}+s^2)+1$. A sufficiently large $C_K$ in
the hypothesis absorbs that charge, $8s+1$ and the two factors of
$N$ in the path union bound. At the last cut the reliable
first-divergence contribution is bounded by
$N^{-12}2^{8s+1}\le 2^{17}N^{-4}$ per position. Active starts
contribute at most $2^{1-16s}$. Proposition~\ref{criterion}
therefore gives vanishing error. Finally, each nonreliable block
costs at most $C''_K s^2\sqrt{B_g x_g}$ by the two cases in
Lemma~\ref{roundcost}. Summing proves the rate estimate.
\end{proof}

\begin{corollary}[A single large block]
On every such tree, width with
$\log L\ge C'_K\sqrt N(1+\log N)$ suffices for dynamic rate at
least
\[
 I(W)-O_K\left(\frac{(1+\log N)^2}{\sqrt N}\right)
\]
with error tending to zero.
\end{corollary}
\begin{proof}
Take just the root as $\mathcal P$ and use $x_g\le1$.
\end{proof}

\subsection{Choosing the partition}

For a fixed permissible maximum size $B_0\ge1$, the best right
side in Proposition~\ref{partition} can be described without
enumerating partitions. Associate with node $g$ the weight
\[
 w(g)=\ind_{\{z_g>N^{-24}\}}\sqrt{B_g x_g}.
\]
At a leaf let $V(g)=w(g)$. For other nodes let
\[
 V(g)=
 \begin{cases}
 \sum_{h} V(h),& B_g>B_0,\\
 \min\{w(g),\sum_h V(h)\},& B_g\le B_0 ,
 \end{cases}
\]
where $h$ runs over the children. Then the minimum partition
weight is $V$ at the root. Indeed a partition of a subtree by
its nodes either consists of its root alone, when permitted, or
restricts to separate partitions of all the child subtrees.
Induction proves the identity, including ties and leaves.

This recursion optimizes a proved upper bound once the channel
parameters are known. It need not optimize block error, and the
parameters of general synthesized channels need not be cheaply
available. Its use is to permit different stopping depths when
branches have quite different reliabilities.

\section{Consequences and remaining questions}

The small-list comparison keeps the full sequence $M_n$ rather
than replacing it by a fitted slope. There is a similar statement
for the larger dynamic lists. For $\theta\in(0,1/2)$ set
$L_n=\lfloor 2^{2^{\theta n}}\rfloor$ and put
$\lambda_j=-\log M_j$. From \eqref{slow},
\[
 0\le\lambda_{j+1}-\lambda_j\le\gamma .
\]
The integer $m(1+\log L_n)$ differs by a bounded amount from
$\lfloor(1-2\theta)n\rfloor$. Consequently
\begin{equation}\label{osc}
 -\log G_n^{\rm dyn}(L_n,e)
 =\theta n+\lambda_{\lfloor(1-2\theta)n\rfloor}
      +O(\log(1+n)).
\end{equation}
Every sufficiently large integer appears as
$\lfloor(1-2\theta)n\rfloor$. Dividing by $n$, the set of
subsequential limits of the left side after division is therefore
precisely
\[
 \left\{\theta+(1-2\theta)z:
  z\ \text{is a subsequential limit of }\lambda_j/j\right\}.
\]
The conclusion continues to hold whenever
$1+\log L_n=N^{\theta+o(1)}$: the index error is $o(n)$, so
the bounded increments change \eqref{osc} by at most $o(n)$.
Thus irregularity of the logarithmic rates, if present, is
transferred by the same affine map as an ordinary limit.

Three questions remain. Can static frozen positions give the
same gain at polynomial values of the logarithmic budget?
Can the polylogarithmic losses in comparing the dynamic gap with
the earlier moment be replaced by absolute factors at fixed
channel and target? And for nonstationary trees, is the correction
in the power-budget converse attainable as a function of
$\theta$? The first asks whether the random separation of
competitors can be implemented by the transform itself. The last
asks for control of the aggregate redundancy in a partition as
the arity cap grows. None of these questions requires a change
to the causal likelihood convention.

\end{document}